\documentclass[11pt]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{xurl}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\DeclareMathOperator{\PR}{PR}
\DeclareMathOperator{\CR}{CR}
\DeclareMathOperator{\MRk}{MR}
\DeclareMathOperator{\SR}{SR}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\crk}{crk}
\DeclareMathOperator{\ncrk}{ncrk}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\im}{im}

\DeclareMathOperator{\row}{row}
\DeclareMathOperator{\Alt}{Alt}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\GL}{GL}

\newcommand{\F}{\mathbb{F}}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\E}{\mathbb{E}}

\newcommand{\cM}{\mathcal{M}}

\title[Dimension-Four Matrix Spaces, Rank-$4$ Rigidity, and Finite-Field Partition Rank]{Improving the $5/3$ Bound for $4$-Dimensional Matrix Spaces,\\
Rank-$4$ Rigidity, and Sharper Finite-Field\\
Multilinear Partition-Rank Bounds}

\author{Tejasvi Singh Tomar}

\date{December 2026}

\begin{document}

\begin{abstract}
We study the relationship between commutative rank $\crk(L)$, non-commutative rank $\ncrk(L)$, and the multilinear partition rank $\PR_F(M)$ of matrices of multilinear forms. First, for $m$-dimensional matrix spaces $L$ over an arbitrary field $F$, set $\alpha_F(m) := \sup_{\dim_F(L) \le m} \ncrk(L)/\crk(L)$ and $M_{F,m}(r) := \max_{\dim_F(L) \le m,\, \crk(L)=r} \ncrk(L)$. Writing each $B \in L$ in block form $\bigl(\begin{smallmatrix} P & Q \\ R & 0 \end{smallmatrix}\bigr)$ relative to an element $A = \diag(I_r, 0)$ of maximal rank, and combining an inequality for compressions derived from $R P Q \equiv 0$ and the expansion of $R Q \equiv 0$ in the pencil parameter $t$ with a divisibility argument in $\overline{F}[x, y]$ on the right-singular Kronecker blocks $L_\varepsilon$, we improve the bound $5/3$ and prove $\alpha_F(4) \le \frac{160}{97} < 1.65$ (and $\alpha_F(m) \le 2 - \frac{34}{97 \cdot 2^{m - 4}}$ for $m \ge 4$). We also determine exact values $M_{F,4}(r) = \lfloor \frac{3}{2} r \rfloor$ for every $0 \le r \le 8$, along with $M_{F,4}(11) \le 17$ and $M_{F,4}(12) \le 19$. Second, we prove a rank-$4$ rigidity theorem: every linear matrix space $Q$ with $\crk(Q) = 4$ and $\ncrk(Q) = 6$ fits inside a $6 \times 6$ block. This determines the exact unconstrained maxima $M(9) = 14$ and $M(10) = 16$ over every field and sharpens the recursive slice-rank bound. Third, for degree-$d$ multilinear matrices $M$ over $\F_q$ of commutative rank $k = \CR(M)$, we show that $\MRk_{\F_q}(M) = k$ whenever $k \le q$ (so for $k \le q$ no $O_d(q^{-1})$ term is needed) and prove $\PR_{\F_q}(M) \le \frac{2^d(q - 1)^d}{2^d(q - 1)^d + q^d - (2 q - 1)^d}\,\CR(M)$ (whenever the denominator is positive), which gives $\frac{4(q - 1)}{q - 3}$ for all $q \ge 4$ at $d = 2$ and halves the leading $O_d(q^{-1})$ error term of Moshkovitz and Zhu for every $d \ge 2$.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Throughout this paper, $F$ denotes an arbitrary field with algebraic closure $\overline{F}$. Let $d \ge 1$ be an integer, and let $x_1 = (x_{1,1}, \dots, x_{1,n_1}), \dots, x_d = (x_{d,1}, \dots, x_{d,n_d})$ be $d$ disjoint tuples of commuting indeterminates. Write $\cM_d$ for the $F$-vector space of multilinear polynomials over $F$ individually linear in each tuple $x_i$ ($i \in [d] := \{1, \dots, d\}$). Following Moshkovitz and Zhu~\cite{MZ26}, an \emph{$\cM_d$-matrix} is an $a \times b$ matrix $M(x_1, \dots, x_d)$ with entries in $\cM_d$. Its three rank parameters are:
\begin{itemize}[leftmargin=2em,itemsep=2pt,topsep=4pt]
  \item the \emph{max-rank} $\MRk_F(M) := \max_{p \in \prod_{i=1}^d F^{n_i}} \rank_F M(p)$;
  \item the \emph{commutative rank} $\CR(M) := \rank_{F(x_1, \dots, x_d)} M(x_1, \dots, x_d)$;
  \item the \emph{partition rank} $\PR_F(M)$, the least integer $R$ such that $M$ is a sum of $R$ multilinear outer products $u((x_i)_{i \in S})\, v((x_i)_{i \in [d] \setminus S})^T$ with $S \subseteq [d]$ allowed to vary across summands.
\end{itemize}
When $d = 1$, an $\cM_1$-matrix corresponds to a linear subspace $L \subseteq \Mat_{c \times b}(F)$ with commutative rank $\crk(L) := \CR(M)$ and non-commutative rank $\ncrk(L) := \ncrk_{\overline{F}}(L)$, the minimum sum $p + q$ of a $(p, q)$-compression of $L_{\overline{F}} := L \otimes_F \overline{F}$ (equivalently, a $(c - p) \times (b - q)$ zero block in adapted bases of $\overline{F}^c$ and $\overline{F}^b$). By Fortin and Reutenauer~\cite[Theorem~1]{FR04} and~\cite[Lemma~2.1]{Tom26c}, minimal compression size is invariant under arbitrary field extensions, so $\PR_F(L) = \ncrk_F(L) = \ncrk(L)$ holds over every field $F$.

Classically, $\crk(L) \le \ncrk(L) \le 2\crk(L) - 1$ for $\crk(L) \ge 1$~\cite{Fla62,FR04,DM18}, and the exterior spaces $X(p, 2p + 1)$ show that the factor $2$ is asymptotically sharp~\cite{DM18}. In~\cite{Tom26c}, we resolved the tightness of Moshkovitz and Zhu's constant $2^d$ across all $d \ge 1$, proved super-logarithmic defects $\Delta(r) := 2r - M(r)$ exceeding every finite product of iterated logarithms, determined exact maxima $M(r) := \max_{\crk(L) = r} \ncrk(L)$ for $0 \le r \le 8$ (with $M(12) \le 21$), and introduced the dimension-dependent ratio
\[
  \alpha_F(m) := \sup_{\substack{L \subseteq \Mat_{c \times b}(F) \\ \dim_F(L) \le m,\; \crk(L) > 0}} \frac{\ncrk(L)}{\crk(L)},
  \qquad
  M_{F, m}(r) := \max_{\substack{L \subseteq \Mat_{c \times b}(F) \\ \dim_F(L) \le m,\; \crk(L) = r}} \ncrk(L),
\]
proving $\alpha_F(1) = \alpha_F(2) = 1$, exact $M_{F, 3}(r) = \lfloor \frac{3}{2} r \rfloor$ ($\alpha_F(3) = \frac{3}{2}$), $\alpha_F(4) \le \frac{5}{3}$, and $M_{F, 4}(6) = 9$.

The following problems remained open from~\cite{MZ26,Tom26c}: whether $\alpha_F(4)$ can be pushed strictly below $5/3$ (toward the conjectured value $3/2$), how far the exact small-rank table of $M(r)$ extends beyond $r = 8$, and how tightly the finite-field bound $\PR_{\F_q}(M) \le (2^d + O_d(q^{-1}))\,\CR(M)$ of~\cite[Theorem~1.1]{MZ26} can be sharpened over small fields $\F_q$. We make progress on each of them.

\subsection{Main results}

For any linear matrix space $Q \subseteq \Mat_{c \times b}(\overline{F})$, write $d_Q := \dim_{\overline{F}} \mathrm{span}\{\im(X) : X \in Q\}$ for its column-space dimension and $d_Q^{\mathrm{row}} := \dim_{\overline{F}} \mathrm{span}\{\row(X) : X \in Q\}$ for its row-space dimension. Our first theorem improves the bound $\alpha_F(4) \le 5/3$ of~\cite{Tom26c}, over every field, and determines $M_{F, 4}(r)$ exactly for $r \le 8$.

\begin{theorem}\label{thm:alpha4}
Let $F$ be any field.
\begin{enumerate}[label=(\arabic*)]
  \item Every linear subspace $L \subseteq \Mat_{c \times b}(F)$ with $\dim_F(L) \le 4$ and $r := \crk(L) \ge 0$ satisfies
  \[
    \ncrk_F(L) = \ncrk(L) \le \frac{160}{97}\, r \qquad \left(\frac{160}{97} \approx 1.64948 < 1.65 < \frac{5}{3}\right).
  \]
  Consequently, $\frac{3}{2} \le \alpha_F(4) \le \frac{160}{97}$, and for every integer $m \ge 4$,
  \[
    2 - \frac{1}{\lceil m/2 \rceil} \le \alpha_F(m) \le 2 - \frac{34}{97 \cdot 2^{m - 4}}.
  \]
  \item For every integer $0 \le r \le 8$,
  \[
    M_{F, 4}(r) = \left\lfloor \frac{3}{2}\, r \right\rfloor \qquad \bigl(\text{values } 0, 1, 3, 4, 6, 7, 9, 10, 12\bigr).
  \]
  Moreover, $M_{F, 4}(11) \le 17$ and $M_{F, 4}(12) \le 19$ (strictly below the unconstrained lower bound $M(12) \ge 20$).
\end{enumerate}
\end{theorem}

Note that part~(1) also recovers $M_{F, 4}(6) = 9$ (proved by a two-branch case analysis in~\cite[Theorem~1.4(4)]{Tom26c}) directly from $\lfloor \frac{160}{97} \cdot 6 \rfloor = 9$.

For an integer $r \ge 1$, let $s_2(r)$ be its binary digit sum and set $I(r; a, b) := \mathbf{1}_{\{\exists\, t \ge 0:\; a \cdot 2^t \le r < b \cdot 2^t\}}$. For an order-$3$ tensor $T \in F^{a \times b \times c}$, let $\SR_F(T)$ denote its slice rank over $F$ and $M(x) := \sum_{i=1}^a x_i T_{i, \cdot, \cdot}$ its slice-matrix pencil. Our second theorem establishes a dimension rigidity property at commutative rank $4$ and extends the exact table of unconstrained maxima $M(r)$ from $r \le 8$ to $r \le 10$.

\begin{theorem}\label{thm:rigidity-m9-m10}
Set $M(r) := \max_{\crk(L) = r} \ncrk(L)$ over all fields and matrix formats.
\begin{enumerate}[label=(\arabic*)]
  \item \emph{(Rank-$4$ rigidity.)} Every linear subspace $Q \subseteq \Mat_{c \times b}(\overline{F})$ with $\crk(Q) = 4$ and $\ncrk(Q) = 6$ fits inside a $6 \times 6$ block after basis changes, i.e., $d_Q = d_Q^{\mathrm{row}} = 6$.
  \item \emph{(Exact $M(9)$ and $M(10)$.)} Over every field $F$, $M(9) = 14$ and $M(10) = 16$, so
  \[
    \bigl(M(0), M(1), \dots, M(10)\bigr) = (0, 1, 3, 4, 6, 7, 10, 11, 13, 14, 16).
  \]
  Consequently, the recursive upper bound $H_{12}^*$ defined by $H_{12}^*(0) = 0$, $H_{12}^*(4) = 6$, $H_{12}^*(5) = 7$, $H_{12}^*(8) = 13$, $H_{12}^*(9) = 14$, $H_{12}^*(10) = 16$, $H_{12}^*(12) = 21$, and $H_{12}^*(r) = r + H_{12}^*(\lfloor r/2 \rfloor)$ otherwise satisfies
  \[
    M(r) \le H_{12}^*(r) = 2r - s_2(r) - I(r; 4, 6) - I(r; 8, 11) - I(r; 12, 13) \qquad (\forall\, r \ge 1).
  \]
  In particular, every $3$-tensor $T \in F^{a \times b \times c}$ with $r := \max_{x \in \overline{F}^a} \rank M(x) \ge 1$ satisfies $\SR_F(T) \le H_{12}^*(r)$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:rigidity-m9-m10}(2) strictly improves the recursive bound $H_{12}(r)$ of~\cite[Theorem~1.2(1)]{Tom26c} by $1$ on every integer in the dyadic intervals $9 \cdot 2^t \le r < 11 \cdot 2^t$ ($t \ge 0$).

Our third theorem sharpens the finite-field multilinear partition-rank upper bounds of Moshkovitz and Zhu~\cite[Lemma~5.6]{MZ26}. We use the defect function of~\cite[Theorem~1.3]{Tom26c},
\[
  \delta_M(k) := 2k - \max_{\substack{x, y \ge 0 \\ x + y \le k}} \Bigl(\min\bigl(k,\, M(x)\bigr) + \min\bigl(k,\, M(y)\bigr)\Bigr).
\]

\begin{theorem}\label{thm:finite-field-pr}
Let $F = \F_q$ be a finite field ($q$ a prime power), let $d \ge 1$, and let $M(x_1, \dots, x_d)$ be an $a \times b$ $\cM_d$-matrix over $\F_q$ with commutative rank $k := \CR(M)$.
\begin{enumerate}[label=(\arabic*)]
  \item \emph{(Commutative rank at most $q$.)} If $k \le q$, then $\MRk_{\F_q}(M) = \CR(M) = k$. In particular, $\PR_{\F_q}(M) = 1$ at $k = 1$, and for every $d \ge 2$ and every $2 \le k \le q$,
  \[
    \PR_{\F_q}(M) \le 4k - \delta_M(k) \quad (d = 2), \qquad \PR_{\F_q}(M) \le 2^d k - d\,\delta_M(k) \quad (d \ge 3),
  \]
  so $\PR_{\F_q}(M) < 2^d k$ with no $O_d(q^{-1})$ loss. The threshold $k \le q$ for $\MRk_{\F_q}(M) = \CR(M)$ is sharp at $k = q + 1$ for every $d \ge 1$.
  \item \emph{(Conditional-expectation bound.)} Whenever
  \[
    D_d(q) := 2^d (q - 1)^d + q^d - (2 q - 1)^d > 0,
  \]
  we have
  \[
    \PR_{\F_q}(M) \le C_d(q)\,\CR(M), \qquad C_d(q) := \frac{2^d (q - 1)^d}{2^d (q - 1)^d + q^d - (2 q - 1)^d}.
  \]
  In particular, $C_1(q) = 2$ for every $q \ge 2$, and at $d = 2$ we have $D_2(q) = (q - 1)(q - 3) > 0$ for every $q \ge 4$; hence
  \[
    \PR_{\F_q}(M) \le \frac{4(q - 1)}{q - 3}\,\CR(M) = \left(4 + \frac{8}{q - 3}\right)\CR(M) \qquad (\forall\, q \ge 4).
  \]
  For every $d \ge 2$, $C_d(q) = 2^d + \frac{d \cdot 2^{d - 1}(2^d - 2)}{q} + O_d(q^{-2})$, cutting the leading $1/q$ error coefficient of~\cite[Lemma~5.6]{MZ26} ($\frac{d \cdot 2^d(2^d - 2)}{q}$) by a factor of $2$.
\end{enumerate}
\end{theorem}

Combined with the extension-field argument of~\cite[Lemma~5.7]{MZ26}, Theorem~\ref{thm:finite-field-pr}(2) also lowers the explicit $d = 2$ constants over the smallest fields: over $\F_2$ from $3600/163 \approx 22.086$ (via $\F_{16}$) to $84/5 = 16.8$ (via $\F_8$), and over $\F_3$ from $1352/95 \approx 14.232$ (via $\F_{27}$) to $32/3 \approx 10.667$ (via $\F_9$).

\emph{Proof overview.} We outline the proofs. For a $4$-dimensional matrix space decomposed around a rank-$r$ element $A = \diag(I_r, 0)$ into $B = \bigl(\begin{smallmatrix} P & Q \\ R & 0 \end{smallmatrix}\bigr)$, any $(p_Q, q_Q)$-compression of $Q$ splits $\{1, \dots, r\}$ into two index sets and leaves a single $3$-dimensional residual submatrix $\mathcal{M}$ uncovered; we use $R Q \equiv 0$ and $R P Q \equiv 0$ modulo the column image of the corresponding block $R_1$ of $R$ to bound $\crk(\mathcal{M})$ linearly in $(r, r_Q, r_R, p_Q, q_Q)$ (all defined in Section~\ref{sec:dim4-lemmas}), to which the $3$-dimensional rank and row-span bounds of~\cite{Tom26c} apply. We combine this with the $t$-coefficients of $R Q \equiv 0$ and a divisibility argument in $\overline{F}[x, y]$ on the right-singular Kronecker blocks $L_\varepsilon$ (which forces the upper-right block of $Q$ to vanish on coordinates of blocks $L_\varepsilon$ with $\varepsilon \ge 2$, forces its product with the upper-left block to vanish on those with $\varepsilon \ge 3$, and bounds the contribution of the $L_2$ blocks to an auxiliary stacked pencil by their number) to obtain seven symmetric inequalities whose integer combination gives $97 N \le 63 r$ and determines $M_{F, 4}(r)$ through $r = 8$. Theorem~\ref{thm:rigidity-m9-m10} needs a different argument: for unconstrained rank-$4$ spaces with $\ncrk(Q) = 6$, we compare ranks in the block-triangular form to rule out all minimal compressions except $p \in \{0, 3, 6\}$, and we extend the $8 \times 6$ obstruction of~\cite{Tom26c} to arbitrary row counts to rule out the $3 \times 3$ alternating type $\Alt_3$ of~\cite{Tom26c} using the higher-order identity $R_Q P_Q Q_Q \equiv 0$, so $d_Q = d_Q^{\mathrm{row}} = 6$; this rigidity rules out $M(9) = 15$ and $M(10) = 17$. For Theorem~\ref{thm:finite-field-pr}, note that over $\F_q$, a homogeneous polynomial of degree $k \le q$ cannot vanish on $\F_q^n$, so $\MRk_{\F_q}(M) = k$; for general $k$, we average Moshkovitz and Zhu's differential Schur-complement rank bound over $p \in \prod \F_q^{n_i}$ using the conditional-expectation bounds $\E[\CR(M[p_S])] \le (q/(q - 1))^{d - |S|} \E[\rank M(p)]$ for each subset $S \subsetneq [d]$, which yields $C_d(q)$ by a binomial identity.

\emph{Organization.} Section~\ref{sec:dim4-lemmas} proves the three structural lemmas for $4$-dimensional spaces (Lemmas~\ref{lem:m-comp},~\ref{lem:t-exp}, and~\ref{lem:deg-kcf}). Section~\ref{sec:alpha4} proves Theorem~\ref{thm:alpha4} and summarizes the small-rank values and bounds in Table~\ref{tab:small-m4}. Section~\ref{sec:rigidity} proves Theorem~\ref{thm:rigidity-m9-m10} (Rank-$4$ Rigidity, $M(9) = 14$, $M(10) = 16$, and $H_{12}^*$). Section~\ref{sec:finite-field} proves Theorem~\ref{thm:finite-field-pr}, compares $C_d(q)$ with~\cite[Lemma~5.6]{MZ26} in Table~\ref{tab:cdq}, and closes with open questions. All proofs are purely algebraic and do not rely on computation; an ancillary Python script accompanying the archival package independently checks the integer identities, Kronecker canonical form (KCF) enumerations, and finite-field bounds.

\section{Structural Lemmas for \texorpdfstring{$4$}{4}-Dimensional Matrix Spaces}\label{sec:dim4-lemmas}

Throughout this section, let $L \subseteq \Mat_{c \times b}(\overline{F})$ be a linear subspace with $\dim_{\overline{F}}(L) = 4$, $r := \crk(L) \ge 1$, $b, c > r$, and $N := \ncrk(L) - r \ge 1$. Choose $A \in L$ of rank $r$ with $A = \diag(I_r, 0)$ and write every $B \in L$ in block form
\[
  B = \begin{pmatrix} P(B) & Q(B) \\ R(B) & 0 \end{pmatrix},
\]
as in~\cite[Lemma~3.1]{Tom26c}, so that $R(B) P(B)^k Q(B) \equiv 0$ for every $k \ge 0$, $r_Q + r_R \le r$ (where $r_Q := \crk(Q)$ and $r_R := \crk(R)$), and $\ncrk(Q), \ncrk(R) \ge N$. Assume in addition that $\dim_{\overline{F}} Q(L) = \dim_{\overline{F}} R(L) = 3$ and $1 \le r_Q \le b - r$, $1 \le r_R \le c - r$.

\begin{lemma}\label{lem:m-comp}
Let $(p_Q, q_Q)$ be any compression of $Q(L)$ with $0 \le p_Q \le r$ and $0 \le q_Q \le b - r$. Then:
\begin{enumerate}[label=(\arabic*)]
  \item $2 N \le 3\bigl(r - r_R - 2 r_Q + p_Q + 2 q_Q\bigr)$;
  \item $3 N + d_R + 6 r_R + 12 r_Q - 5 p_Q - 12 q_Q \le 7 r$.
\end{enumerate}
Symmetrically, for any compression $(p_R, q_R)$ of $R(L)$ with $0 \le p_R \le c - r$ and $0 \le q_R \le r$:
\begin{enumerate}[label=(\arabic*),start=3]
  \item $2 N \le 3\bigl(r - r_Q - 2 r_R + q_R + 2 p_R\bigr)$;
  \item $3 N + d_Q + 6 r_Q + 12 r_R - 5 q_R - 12 p_R \le 7 r$.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts~(3) and~(4) follow from parts~(1) and~(2) applied to $L^T$, under which $Q \leftrightarrow R^T$, $r_Q \leftrightarrow r_R$, $d_Q \leftrightarrow d_R$, and $(p_Q, q_Q) \leftrightarrow (q_R, p_R)$. For parts~(1) and~(2), apply a basis change on $\overline{F}^{b - r}$ together with simultaneous inverse basis changes on rows and columns $\{1, \dots, r\}$ of $B$ (applying $U$ on rows and $U^{-1}$ on columns, which preserves $A = \diag(I_r, 0)$ and $R P^k Q \equiv 0$) so that
\[
  Q(B) = \begin{pmatrix} Q_{11}(B) & Q_{12}(B) \\ Q_{21}(B) & 0 \end{pmatrix},
\]
where $Q_{11}, Q_{12}$ occupy $p_Q$ rows (index set $S_1$), $Q_{21}$ occupies $r - p_Q$ rows (index set $S_2$) and $q_Q$ columns, and $Q_{12}$ occupies $b - r - q_Q$ columns. Partitioning $P$ and $R$ according to $S_1 \sqcup S_2$ yields
\[
  B = \begin{pmatrix} P_{11}(B) & P_{12}(B) & Q_{11}(B) & Q_{12}(B) \\ P_{21}(B) & P_{22}(B) & Q_{21}(B) & 0 \\ R_1(B) & R_2(B) & 0 & 0 \end{pmatrix}.
\]
Define the residual submatrix
\[
  \mathcal{M}(B) := \begin{pmatrix} P_{21}(B) & Q_{21}(B) \\ R_1(B) & 0 \end{pmatrix} \in \Mat_{((r - p_Q) + (c - r)) \times (p_Q + q_Q)}(\overline{F}),
\]
allowing empty blocks in the boundary cases $p_Q \in \{0, r\}$ or $q_Q \in \{0, b - r\}$.

Because $S_1 \cap S_2 = \emptyset$ and $A = \diag(I_r, 0)$, we have $\mathcal{M}(A) = 0$, so $\dim_{\overline{F}} \mathcal{M}(L) \le 3$. Let $(U_{\mathcal{M}}, V_{\mathcal{M}})$ realize a minimal compression of $\mathcal{M}$, acting on row blocks $\{2, 3\}$ (where column block $4$ vanishes and column block $2$ is covered by $S_2$) and column blocks $\{1, 3\}$ (where row block $1$ is covered by $S_1$). Taking the $p_Q$ rows of $S_1$, the $r - p_Q$ columns of $S_2$, and the minimal compression of $\mathcal{M}$ leaves only zero blocks uncovered. Hence $r + N = \ncrk(L) \le p_Q + (r - p_Q) + \ncrk(\mathcal{M})$, so $\ncrk(\mathcal{M}) \ge N$. Moreover, $R_1$ is a row-submatrix of $\mathcal{M}$ supported in its first $p_Q$ columns, so $d^{\mathrm{row}}(\mathcal{M}) \ge d^{\mathrm{row}}(R_1)$. Since $R = \begin{pmatrix} R_1 & R_2 \end{pmatrix}$ and $R_2$ has $r - p_Q$ columns, $d_R \le d^{\mathrm{row}}(R_1) + (r - p_Q)$ and therefore
\[
  d^{\mathrm{row}}(\mathcal{M}) \ge d_R + p_Q - r.
\]

Now choose $B_0 \in L$ in the nonempty Zariski-open subset over $\overline{F}$ where $\mathcal{M}, R, R_1, Q, Q_{12}$ all attain their commutative ranks, and evaluate every block at $B_0$. Let $\pi : \overline{F}^{c - r} \to \overline{F}^{c - r}/\im(R_1)$ be the quotient map. Then $\pi \circ R_1 = 0$ and $\im(\pi \circ R_2) = (\im R_1 + \im R_2)/\im(R_1) = \im(R)/\im(R_1)$, so $\rank(\pi \circ R_2) = r_R - \rank(R_1)$ and $\dim \ker(\pi \circ R_2) = (r - p_Q) - r_R + \rank(R_1)$ inside $\overline{F}^{r - p_Q}$. Set $W := \im(Q_{12}) \oplus \overline{F}^{q_Q} \subseteq \overline{F}^{p_Q} \oplus \overline{F}^{q_Q}$.
\begin{itemize}[leftmargin=2em]
  \item From $R Q = 0$ on the last $b - r - q_Q$ columns, $R_1 Q_{12} = 0$, so $R_1(\im Q_{12}) = \{0\}$.
  \item From $R P Q = 0$ on the last $b - r - q_Q$ columns, $(R_1 P_{11} + R_2 P_{21}) Q_{12} = 0$; applying $\pi$ gives $(\pi \circ R_2) P_{21} Q_{12} = 0$, so $P_{21}(\im Q_{12}) \subseteq \ker(\pi \circ R_2)$.
  \item From $R Q = 0$ on columns $\{r + 1, \dots, r + q_Q\}$, $R_1 Q_{11} + R_2 Q_{21} = 0$; applying $\pi$ gives $(\pi \circ R_2) Q_{21} = 0$, so $\im(Q_{21}) \subseteq \ker(\pi \circ R_2)$.
\end{itemize}
Therefore $\mathcal{M}(W) \subseteq \ker(\pi \circ R_2) \oplus \{0\}$, which gives $\dim \mathcal{M}(W) \le r - p_Q - r_R + \rank(R_1)$. Adding $\codim(W) = p_Q - \rank(Q_{12})$ shows that
\[
  \crk(\mathcal{M}) = \rank(\mathcal{M}) \le \dim \mathcal{M}(W) + \bigl(p_Q - \rank(Q_{12})\bigr) \le r - r_R + \rank(R_1) - \rank(Q_{12}).
\]
From $R_1 Q_{12} = 0$ inside $\overline{F}^{p_Q}$, we have $\rank(R_1) \le p_Q - \rank(Q_{12})$. Because $Q$ is obtained from $\binom{Q_{12}}{0}$ by adjoining $q_Q$ columns, $\rank(Q_{12}) \ge r_Q - q_Q$; this also holds when $r_Q - q_Q < 0$. Substituting both bounds gives
\[
  \crk(\mathcal{M}) \le r - r_R - 2 r_Q + p_Q + 2 q_Q.
\]
Finally, since $\dim_{\overline{F}} \mathcal{M}(L) \le 3$, applying~\cite[Theorem~1.4(2)]{Tom26c} yields $2 N \le 2\ncrk(\mathcal{M}) \le 3\crk(\mathcal{M})$, proving~(1), and applying~\cite[Theorem~1.4(3)]{Tom26c} yields $d_R + p_Q - r \le d^{\mathrm{row}}(\mathcal{M}) \le 3(2\crk(\mathcal{M}) - N)$, which rearranges to~(2).
\end{proof}

We next set up Kronecker canonical form coordinates for $Q(L)$. Pick $B_0 \in L$ with $\rank Q(B_0) = r_Q$ and extend $(A, B_0)$ to a basis $(A, B_0, B_1, B_2)$ of $L$, parametrizing $B = s A + t B_0 + x B_1 + y B_2$. Then $Q = Q(t, x, y)$ and $R = R(t, x, y)$ are linear matrices in the same three variables $(t, x, y)$ satisfying $R(t, x, y) Q(t, x, y) \equiv 0$. Applying basis changes on $\overline{F}^{b - r}$ and conjugation on $\{1, \dots, r\}$ (preserving $A = \diag(I_r, 0)$ and $R Q \equiv 0$), put $Q(1, 0, 0) = \diag(I_{r_Q}, 0)$ and
\[
  Q(t, x, y) = \begin{pmatrix} t I_{r_Q} + P_Q(x, y) & Q_Q(x, y) \\ R_Q(x, y) & 0 \end{pmatrix},
\]
where the $2$-dimensional pencil $R_Q(x, y)$ is in Kronecker canonical form over $\overline{F}$~\cite[Ch.~XII]{Gan59} (with the convention of~\cite[Theorem~1.4(3)]{Tom26c} for degenerate $0$- and $1$-dimensional pencils):
\begin{itemize}[leftmargin=2em]
  \item regular blocks $R_{\mathrm{reg}}$ of total size $m_{\mathrm{reg}} \times m_{\mathrm{reg}}$;
  \item left-singular blocks $R_{\mathrm{left}} = \bigoplus_{j=1}^{m_2} L_{\eta_j}^T$ ($\eta_j \ge 1$) of total size $(r_2 + m_2) \times r_2$, where $r_2 := \sum \eta_j$ and $m_2 = m_2^{(1)} + m_2^{(\ge 2)}$ counts blocks with $\eta_j = 1$ and $\eta_j \ge 2$ respectively, so $r_2 \ge m_2^{(1)} + 2 m_2^{(\ge 2)}$;
  \item right-singular blocks $R_{\mathrm{right}} = \bigoplus_{i=1}^{m_1} L_{\varepsilon_i}$ ($\varepsilon_i \ge 1$) of total size $r_1 \times (r_1 + m_1)$, where $r_1 := \sum \varepsilon_i$, refined into $m_1^{(1)}$ blocks $L_1$ ($\varepsilon_i = 1$), $m_1^{(2)}$ blocks $L_2$ ($\varepsilon_i = 2$), and $m_1^{(\ge 3)}$ blocks with $\varepsilon_i \ge 3$ of total rank $r_1^{(\ge 3)} := \sum_{\varepsilon_i \ge 3} \varepsilon_i \ge 3 m_1^{(\ge 3)}$;
  \item $z_0$ zero columns and $z_{\mathrm{row}}$ zero rows.
\end{itemize}
Partition $\{1, \dots, r_Q\} = I_{\mathrm{inj}} \sqcup I_{\mathrm{rest}}$ where $I_{\mathrm{inj}}$ indexes the $m_{\mathrm{reg}} + r_2$ columns of $R_{\mathrm{inj}} := R_{\mathrm{reg}} \oplus R_{\mathrm{left}}$ and $I_{\mathrm{rest}} = I_1 \sqcup I_2 \sqcup I_{\ge 3} \sqcup I_{z_0}$ indexes the columns of $L_1^{\oplus m_1^{(1)}}$, $L_2^{\oplus m_1^{(2)}}$, $R_{\mathrm{right}}^{(\ge 3)}$, and the $z_0$ zero columns. Partition rows $\{r_Q + 1, \dots, r\} = J_{\mathrm{inj}} \sqcup J_{\mathrm{right}} \sqcup Z_{\mathrm{row}}$ correspondingly, with $J_{\mathrm{right}} = J_1 \sqcup J_2 \sqcup J_{\ge 3}$. Set $r_{Q_Q} := \crk(Q_Q)$, and note that
\begin{equation}\label{eq:rQ-refined}
  r_Q = m_{\mathrm{reg}} + r_2 + 2 m_1^{(1)} + 3 m_1^{(2)} + r_1^{(\ge 3)} + m_1^{(\ge 3)} + z_0.
\end{equation}
Since $\dim_{\overline{F}} Q_Q \le 2$,~\cite[Lemma~3.1(2) and Theorem~1.4(1)]{Tom26c} directly give
\begin{equation}\label{eq:comp-a}
  N \le \ncrk(Q) \le r_Q + \ncrk(Q_Q) = r_Q + r_{Q_Q}.
\end{equation}

\begin{lemma}\label{lem:t-exp}
In the Kronecker canonical form coordinates above:
\begin{enumerate}[label=(\arabic*)]
  \item $d_Q = r - z_{\mathrm{row}} = 2 m_{\mathrm{reg}} + 2 r_2 + m_2^{(1)} + m_2^{(\ge 2)} + 3 m_1^{(1)} + 5 m_1^{(2)} + 2 r_1^{(\ge 3)} + m_1^{(\ge 3)} + z_0$;
  \item all $z_0$ columns of $R(t, x, y)$ indexed by $I_{z_0}$ vanish identically, so $d_R \le r - z_0$;
  \item $N \le \ncrk(R) \le r - r_Q + m_2^{(1)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If a constant row vector $(u^T, v^T) \in (\overline{F}^{r_Q})^\vee \oplus (\overline{F}^{r - r_Q})^\vee$ satisfies $(u^T, v^T) Q(t, x, y) \equiv 0$, its $t$-coefficient yields $u^T I_{r_Q} = 0$, so $u = 0$ and $v^T R_Q(x, y) \equiv 0$. Because every block of $R_{\mathrm{reg}}, R_{\mathrm{left}}, R_{\mathrm{right}}$ has full $\overline{F}$-row span, $\ker(R_Q^T) \cap (\overline{F}^{r - r_Q})^\vee$ is precisely the $z_{\mathrm{row}}$-dimensional space supported on $Z_{\mathrm{row}}$. Thus $d_Q = r - z_{\mathrm{row}} = r_Q + m_{\mathrm{reg}} + r_2 + m_2 + r_1$, which expands via~\eqref{eq:rQ-refined} to the stated formula.

(2) Partition $P_Q = \bigl(\begin{smallmatrix} P_{Q,11} & P_{Q,12} \\ P_{Q,21} & P_{Q,22} \end{smallmatrix}\bigr)$ along $I_{\mathrm{inj}} \sqcup I_{\mathrm{rest}}$ and partition the $r$ columns of $R(t, x, y)$ along $I_{\mathrm{inj}} \sqcup I_{\mathrm{rest}} \sqcup J_{\mathrm{inj}} \sqcup J_{\mathrm{right}} \sqcup Z_{\mathrm{row}}$ as $R = \begin{pmatrix} R_1 & R_2 & R_3 & R_4 & R_5 \end{pmatrix}$, writing $R_\ell(t, x, y) = t R_\ell^{(t)} + R_\ell^{(x, y)}(x, y)$. On column blocks $I_{\mathrm{inj}}$ and $I_{\mathrm{rest}}$, the identity $R(t, x, y) Q(t, x, y) \equiv 0$ reads
\[
  R_1(t I + P_{Q,11}) + R_2 P_{Q,21} + R_3 R_{\mathrm{inj}} \equiv 0, \qquad
  R_1 P_{Q,12} + R_2(t I + P_{Q,22}) + R_4 \begin{pmatrix} R_{\mathrm{right}} & 0_{r_1 \times z_0} \end{pmatrix} \equiv 0.
\]
Extracting both $t^2$-coefficients simultaneously yields $R_1^{(t)} = 0$ and $R_2^{(t)} = 0$. Substituting $R_1^{(t)} = R_2^{(t)} = 0$ and extracting both $t^1$-coefficients then gives
\begin{equation}\label{eq:t1-syz}
  R_1(x, y) = -R_3^{(t)} R_{\mathrm{inj}}(x, y), \qquad
  R_2(x, y) = -R_4^{(t)} \begin{pmatrix} R_{\mathrm{right}}(x, y) & 0_{r_1 \times z_0} \end{pmatrix}.
\end{equation}
On the $z_0$ columns $I_{z_0} \subseteq I_{\mathrm{rest}}$, both $R_2^{(t)}$ and $R_2^{(x, y)}$ vanish identically, so $d_R \le r - z_0$.

(3) Delete the $z_{\mathrm{row}} = r - d_Q$ columns $Z_{\mathrm{row}}$ of $R$ to obtain $\widetilde{R} = \begin{pmatrix} R_1 & R_2 & R_3 & R_4 \end{pmatrix}$ on $d_Q$ columns, and let $\widetilde{Q}$ be the $d_Q$ nonzero rows of $Q$. Then $\widetilde{R} \widetilde{Q} \equiv 0$ inside $\overline{F}^{d_Q}$ and $\crk(\widetilde{Q}) = r_Q$, so $\crk(\widetilde{R}) \le d_Q - r_Q$. Put $\widetilde{k}_t := \rank(\widetilde{R}(1, 0, 0)) \le \crk(\widetilde{R}) \le d_Q - r_Q$. Choose $W \in \GL_{c - r}(\overline{F})$ acting on all of $R = \begin{pmatrix} \widetilde{R} & R_5 \end{pmatrix}$ on the left so that $W \widetilde{R}(1, 0, 0) = \begin{pmatrix} 0 & 0 & W R_3^{(t)} & W R_4^{(t)} \end{pmatrix}$ is supported in its top $\widetilde{k}_t$ rows. On the remaining bottom rows, $(W R_3^{(t)})_{\mathrm{bot}} = 0$ and $(W R_4^{(t)})_{\mathrm{bot}} = 0$; multiplying~\eqref{eq:t1-syz} on the left by $W$ shows that $(W R_1)_{\mathrm{bot}} \equiv 0$ and $(W R_2)_{\mathrm{bot}} \equiv 0$. Hence the $(x, y)$-terms of $(W \widetilde{R})_{\mathrm{bot}} \widetilde{Q} \equiv 0$ reduce to
\[
  (W R_3)_{\mathrm{bot}}(x, y)\, R_{\mathrm{inj}}(x, y) \equiv 0, \qquad (W R_4)_{\mathrm{bot}}(x, y)\, R_{\mathrm{right}}(x, y) \equiv 0.
\]
Since $R_{\mathrm{right}}$ has full row rank over $\overline{F}(x, y)$, $(W R_4)_{\mathrm{bot}} \equiv 0$; since $R_{\mathrm{reg}}$ is invertible over $\overline{F}(x, y)$, $(W R_3)_{\mathrm{bot}}$ vanishes on $R_{\mathrm{reg}}$. On any block $L_\eta^T(x, y)$ (size $(\eta + 1) \times \eta$ with $x$ on $(i, i)$ and $y$ on $(i + 1, i)$), write $\overline{F}[x, y]_1 := \mathrm{span}_{\overline{F}}(x, y)$ (including $0$). A vector $(\ell_0, \dots, \ell_\eta) \in (\overline{F}[x, y]_1)^{\eta + 1}$ satisfies $(\ell_0, \dots, \ell_\eta) L_\eta^T \equiv 0$ if and only if $x \ell_{i - 1} + y \ell_i \equiv 0$ ($1 \le i \le \eta$) in the UFD $\overline{F}[x, y]$. If $\eta \ge 2$, then both $x$ and $y$ divide $\ell_1$, forcing $\ell_1 \equiv 0$ and hence $\ell_0 = \dots = \ell_\eta \equiv 0$. If $\eta = 1$, then $(\ell_0, \ell_1) = \lambda(y, -x)$ for some $\lambda \in \overline{F}$.

Thus every row of $(W \widetilde{R})_{\mathrm{bot}}$ lies in the $\overline{F}$-span of the $m_2^{(1)}$ fixed row vectors placing $(y, -x)$ on each block $L_1^T$. Row operations supported strictly on the bottom rows of $W R$ reduce $(W \widetilde{R})_{\mathrm{bot}}$ to at most $m_2^{(1)}$ nonzero rows while leaving $W R_5$ covered by the $z_{\mathrm{row}}$ columns of $Z_{\mathrm{row}}$. Covering $W R$ by those $z_{\mathrm{row}} = r - d_Q$ columns, the top $\widetilde{k}_t \le d_Q - r_Q$ rows, and at most $m_2^{(1)}$ bottom rows gives $N \le \ncrk(R) \le (r - d_Q) + (d_Q - r_Q) + m_2^{(1)} = r - r_Q + m_2^{(1)}$.
\end{proof}

\begin{lemma}\label{lem:deg-kcf}
In the refined Kronecker canonical form coordinates of $Q(L)$ above:
\begin{enumerate}[label=(\arabic*)]
  \item $Q_Q(x, y)$ vanishes identically on $I_{\mathrm{inj}} \sqcup I_2 \sqcup I_{\ge 3}$, so $r_{Q_Q} \le m_1^{(1)} + z_0$;
  \item $P_{Q,\, I_{\ge 3},\, I_1 \cup I_{z_0}}(x, y)\, Q_{Q,\, I_1 \cup I_{z_0}}(x, y) \equiv 0$;
  \item $Q(L)$ admits a $(p_Q, q_Q)$-compression ($0 \le p_Q \le r$, $0 \le q_Q \le b - r$) satisfying both
  \[
    p_Q + q_Q \le r_Q + 2 m_1^{(1)} + m_1^{(2)} + z_0 - r_{Q_Q}, \qquad
    p_Q + 2 q_Q \le 2 r_Q + 2 m_1^{(1)} + 3 m_1^{(2)} + 2 z_0 - 3 r_{Q_Q}.
  \]
  Consequently,
  \[
    N \le r_Q + 2 m_1^{(1)} + m_1^{(2)} + z_0 - r_{Q_Q}, \qquad
    2 N \le 3\bigl(r - r_R + 2 m_1^{(1)} + 3 m_1^{(2)} + 2 z_0 - 3 r_{Q_Q}\bigr).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) On $I_{\mathrm{inj}}$, injectivity of $R_{\mathrm{inj}}$ gives $Q_{Q, I_{\mathrm{inj}}} \equiv 0$. On any right-singular block $L_\varepsilon(x, y)$ (size $\varepsilon \times (\varepsilon + 1)$ with $x$ on $(i, i)$ and $y$ on $(i, i + 1)$), a homogeneous degree-$d$ vector $(v_0, \dots, v_\varepsilon)^T \in (\overline{F}[x, y]_d)^{\varepsilon + 1}$ satisfies $L_\varepsilon v \equiv 0$ if and only if $x v_{i - 1} + y v_i \equiv 0$ ($1 \le i \le \varepsilon$) in the UFD $\overline{F}[x, y]$. Induction yields $x^i \mid v_i$ and $y^{\varepsilon - i} \mid v_i$ for all $0 \le i \le \varepsilon$; when $\varepsilon \ge 2$, $x y^{\varepsilon - 1} \mid v_1$. Whenever $\varepsilon > d$, $\deg(x y^{\varepsilon - 1}) = \varepsilon > d$ implies $v_1 \equiv 0$ and hence $v_0 = \dots = v_\varepsilon \equiv 0$. Applying this at $d = 1$ ($\varepsilon \ge 2$) shows that $Q_Q$ vanishes on $I_2 \sqcup I_{\ge 3}$. Thus $Q_Q$ is supported on $I_1 \sqcup I_{z_0}$ ($2 m_1^{(1)} + z_0$ rows) and satisfies $R_{\mathrm{right}}^{(1)} Q_{Q, I_1} \equiv 0$ (where $R_{\mathrm{right}}^{(1)} = L_1^{\oplus m_1^{(1)}}$ has rank $m_1^{(1)}$), so $r_{Q_Q} \le (2 m_1^{(1)} + z_0) - m_1^{(1)} = m_1^{(1)} + z_0$.

(2) Restricting $R_Q(x, y) P_Q(x, y) Q_Q(x, y) \equiv 0$ to rows $J_{\ge 3}$ (where $R_Q$ is supported only on columns $I_{\ge 3}$ and $Q_Q$ vanishes outside $I_1 \sqcup I_{z_0}$) gives $R_{\mathrm{right}}^{(\ge 3)}\bigl(P_{Q,\, I_{\ge 3},\, I_1 \cup I_{z_0}} Q_{Q,\, I_1 \cup I_{z_0}}\bigr) \equiv 0$. Because every entry of $P_Q Q_Q$ is homogeneous of degree $d = 2$ and every block of $R_{\mathrm{right}}^{(\ge 3)}$ has $\varepsilon \ge 3 > 2$, part~(1) at $d = 2$ yields $P_{Q,\, I_{\ge 3},\, I_1 \cup I_{z_0}} Q_{Q,\, I_1 \cup I_{z_0}} \equiv 0$.

(3) Set $I_{\mathrm{col}} := I_{\mathrm{inj}} \sqcup I_{\ge 3} \sqcup I_2$ (size $m_{\mathrm{reg}} + r_2 + 3 m_1^{(2)} + r_1^{(\ge 3)} + m_1^{(\ge 3)}$) and $I_{\mathrm{row}} := I_1 \sqcup I_{z_0}$ (size $2 m_1^{(1)} + z_0$). Form the $2$-dimensional stacked pencil
\[
  M_{\mathrm{stack}}^{**}(x, y) := \begin{pmatrix} P_{Q,\, I_{\mathrm{col}},\, I_{\mathrm{row}}}(x, y) \\ R_{\mathrm{right}}^{(1)}(x, y) \;\; 0_{m_1^{(1)} \times z_0} \end{pmatrix}
\]
with $2 m_1^{(1)} + z_0$ columns and row blocks $I_{\mathrm{col}} \sqcup J_1$. On the $r_{Q_Q}$-dimensional subspace $\im(Q_{Q, I_{\mathrm{row}}}) \subseteq \overline{F}(x, y)^{2 m_1^{(1)} + z_0}$, the product $M_{\mathrm{stack}}^{**} Q_{Q, I_{\mathrm{row}}}$ vanishes on rows $I_{\mathrm{inj}}$ (injectivity of $R_{\mathrm{inj}}$), $I_{\ge 3}$ (part~(2)), and $J_1$ ($R_{\mathrm{right}}^{(1)} Q_{Q, I_1} \equiv 0$). On rows $I_2$, $R_{\mathrm{right}}^{(2)}(P_{Q, I_2, I_{\mathrm{row}}} Q_{Q, I_{\mathrm{row}}}) \equiv 0$, so each of the $m_1^{(2)}$ blocks $L_2$ restricts its $3$-row image to the $1$-dimensional right kernel $\ker(L_2)$ over $\overline{F}(x, y)$; hence the total image has dimension at most $m_1^{(2)}$. Thus $\dim \ker(M_{\mathrm{stack}}^{**}) \ge r_{Q_Q} - m_1^{(2)}$; this also holds when $r_{Q_Q} < m_1^{(2)}$. Since $R_{\mathrm{right}}^{(1)}$ is a row-submatrix of rank $m_1^{(1)}$,
\[
  m_1^{(1)} \le \crk\bigl(M_{\mathrm{stack}}^{**}\bigr) \le 2 m_1^{(1)} + z_0 - r_{Q_Q} + m_1^{(2)}.
\]
Put $\Delta_M := \crk(M_{\mathrm{stack}}^{**}) - m_1^{(1)} \in [0,\; m_1^{(1)} + m_1^{(2)} + z_0 - r_{Q_Q}]$. Place $M_{\mathrm{stack}}^{**}$ in Kronecker canonical form over $\overline{F}$ (with $\tilde{m}_{\mathrm{reg}}$ regular blocks, $\tilde{m}_1$ right-singular blocks of total rank $\tilde{r}_1 \ge \tilde{m}_1$, $\tilde{m}_2$ left-singular blocks of total rank $\tilde{r}_2$, and $\tilde{z}_0$ zero columns). The column count reads $2 m_1^{(1)} + z_0 = (m_1^{(1)} + \Delta_M) + \tilde{m}_1 + \tilde{z}_0$, so $\tilde{m}_1 + \tilde{z}_0 = m_1^{(1)} + z_0 - \Delta_M$. Because regular blocks and all $\widetilde{L}_\alpha, \widetilde{L}_\beta^T$ ($\alpha, \beta \ge 1$) have trivial constant right kernel, $\tilde{z}_0 = \dim_{\overline{F}}\{v \in \overline{F}^{2 m_1^{(1)} + z_0} : M_{\mathrm{stack}}^{**}(x, y) v \equiv 0\}$. Every such constant vector $v$ annihilates the row-submatrix $\begin{pmatrix} R_{\mathrm{right}}^{(1)} & 0_{m_1^{(1)} \times z_0} \end{pmatrix}$, whose constant right kernel has dimension $z_0$; hence $\tilde{z}_0 \le z_0$ and $\tilde{r}_1 \ge \tilde{m}_1 = m_1^{(1)} + (z_0 - \tilde{z}_0) - \Delta_M \ge m_1^{(1)} - \Delta_M$.

Take the minimal KCF compression $(p_M, q_M)$ of $M_{\mathrm{stack}}^{**}$ using $p_M := \tilde{m}_{\mathrm{reg}} + \tilde{r}_1$ rows and $q_M := \tilde{r}_2$ columns. Then $p_M + q_M = m_1^{(1)} + \Delta_M$ and $q_M = (m_1^{(1)} + \Delta_M) - \tilde{m}_{\mathrm{reg}} - \tilde{r}_1 \le 2\Delta_M$, so $p_M + 2 q_M \le m_1^{(1)} + 3\Delta_M \le 4 m_1^{(1)} + 3 m_1^{(2)} + 3 z_0 - 3 r_{Q_Q}$. Let $(U_M, V_M)$ realize $(p_M, q_M)$ on rows $I_{\mathrm{col}} \sqcup J_1$ and columns $I_{\mathrm{row}}$. Because $Q_Q$ vanishes on $I_{\mathrm{col}} \sqcup J_1$ (part~(1)) and $R_Q$ vanishes on $(J_{\mathrm{inj}} \sqcup J_{\ge 3} \sqcup J_2 \sqcup Z_{\mathrm{row}}) \times I_{\mathrm{row}}$, taking rows $I_{\mathrm{row}}$ plus the $p_M$ rows of $U_M$ ($p_Q := 2 m_1^{(1)} + z_0 + p_M \le r_Q + m_1^{(1)} \le r$) and columns $I_{\mathrm{col}}$ plus the $q_M$ columns of $V_M$ ($q_Q := |I_{\mathrm{col}}| + q_M \le r_Q \le b - r$) leaves only zero blocks of $Q(L)$ uncovered. Computing $p_Q + q_Q = r_Q + m_1^{(1)} + \Delta_M$ and $p_Q + 2 q_Q = 2|I_{\mathrm{col}}| + (2 m_1^{(1)} + z_0) + (p_M + 2 q_M)$ gives both compression bounds, and substituting into Lemma~\ref{lem:m-comp}(1) yields the final inequality.
\end{proof}

\section{Bounds for \texorpdfstring{$\alpha_F(4)$}{alpha\_F(4)} and Exact Small-Rank Maxima}\label{sec:alpha4}

We now prove Theorem~\ref{thm:alpha4}, beginning with the general bound $\alpha_F(4) \le \frac{160}{97}$ and then determining $M_{F, 4}(r)$ for small $r$.

\begin{proof}[Proof of Theorem~\ref{thm:alpha4}(1)]
Let $L \subseteq \Mat_{c \times b}(F)$ satisfy $\dim_F(L) \le 4$ and $r := \crk(L) \ge 0$. The case $r = 0$ is trivial, since $L = \{0\}$. Assume $r \ge 1$. By~\cite[Lemma~2.1]{Tom26c}, we pass to $L_{\overline{F}}$ and set $N := \ncrk(L_{\overline{F}}) - r$. If $N \le \frac{3}{5} r$, then $\ncrk(L) \le \frac{8}{5} r < \frac{160}{97} r$ holds immediately. In particular, $N \le \frac{3}{5} r$ holds whenever $b \le r$ or $c \le r$ (where $N \le 0$), whenever $\dim_{\overline{F}}(L_{\overline{F}}) \le 3$ (where $N \le \frac{1}{2} r$ by~\cite[Theorem~1.4(2)]{Tom26c}), or whenever $\dim_{\overline{F}} Q(L_{\overline{F}}) \le 2$. In the last case,~\cite[Theorem~1.4(1)--(2)]{Tom26c} give $N \le \ncrk(Q) = r_Q$ and $2 N \le 2\ncrk(R) \le 3 r_R$, whence $5 N \le 3(r_Q + r_R) \le 3 r$; the case $\dim_{\overline{F}} R(L_{\overline{F}}) \le 2$ is symmetric.

Assume therefore that $N > \frac{3}{5} r$. Then $b, c \ge r + N > r$, $\dim_{\overline{F}}(L_{\overline{F}}) = 4$, $\dim_{\overline{F}} Q = \dim_{\overline{F}} R = 3$, and $r_R \ge \frac{2}{3} N > \frac{2}{5} r$ yields $1 \le r_Q \le r - r_R < \frac{3}{5} r < N \le b - r$ and symmetrically $1 \le r_R < c - r$. Thus Lemmas~\ref{lem:m-comp}--\ref{lem:deg-kcf} apply to $Q(L_{\overline{F}})$, with parameters $m_{\mathrm{reg}}, r_2, m_2^{(1)}, m_2^{(\ge 2)}$ and $m_1^{(1)}, m_1^{(2)}, r_1^{(\ge 3)}, m_1^{(\ge 3)}, z_0, r_{Q_Q}$, and symmetrically to $R(L_{\overline{F}})^T$, keeping the same $A = \diag(I_r, 0)$ and using capitalized parameters $M_{\mathrm{reg}}, R_2, \dots, Z_0, r_{R_R}$. The two sets of inequalities couple only through the $(L_{\overline{F}}, A)$-invariants $r, N, r_Q, r_R, d_Q, d_R$.

For $Q$, we have seven inequalities (each holding symmetrically for $R^T$):
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item $m_2^{(1)} + 2 m_2^{(\ge 2)} - r_2 \le 0$ (weight $18$);
  \item $d_Q - 2 m_{\mathrm{reg}} - 2 r_2 - m_2^{(1)} - m_2^{(\ge 2)} - 3 m_1^{(1)} - 5 m_1^{(2)} - 2 r_1^{(\ge 3)} - m_1^{(\ge 3)} - z_0 \le 0$ (Lemma~\ref{lem:t-exp}(1), weight $18$);
  \item $N - r_Q - r_{Q_Q} \le 0$ (bound~\eqref{eq:comp-a}, weight $57$);
  \item $N - r_Q - 2 m_1^{(1)} - m_1^{(2)} - z_0 + r_{Q_Q} \le 0$ (Lemma~\ref{lem:deg-kcf}(3), weight $12$);
  \item $d_R + z_0 \le r$ (Lemma~\ref{lem:t-exp}(2), weight $6$);
  \item $2 N + 3 r_R - 6 m_1^{(1)} - 9 m_1^{(2)} - 6 z_0 + 9 r_{Q_Q} \le 3 r$ (Lemma~\ref{lem:deg-kcf}(3), weight $5$);
  \item $3 N + d_R - 5 d_Q + 6 r_R + 12 r_Q \le 7 r$ (Lemma~\ref{lem:m-comp}(2) at $(d_Q, 0)$, weight $6$).
\end{enumerate}
Summing~(i)--(vii) with weights $(18, 18, 57, 12, 6, 5, 6)$ together with the symmetric seven inequalities for $R^T$ with the same weights, every variable cancels or retains a nonnegative coefficient:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
  \item $N$: $2(57 + 12 + 10 + 18) = 194$; \quad right-hand side: $2(6 + 15 + 42)\, r = 126\, r$;
  \item $d_Q, d_R$: $18 + 6 + 6 - 30 = 0$; \quad $r_{Q_Q}, r_{R_R}$: $-57 + 12 + 45 = 0$; \quad $m_2^{(1)}, M_2^{(1)}$: $18 - 18 = 0$;
  \item $r_2, R_2$: $(-18 - 36 - 57 - 12 + 72) + (15 + 36) = 0$; \quad $z_0, Z_0$: $(-18 - 57 - 24 + 6 - 30 + 72) + 51 = 0$;
  \item $m_1^{(1)}, M_1^{(1)}$: $(-54 - 114 - 48 - 30 + 144) + (30 + 72) = 0$;
  \item $m_2^{(\ge 2)}, M_2^{(\ge 2)}$: $+18$; \quad $m_{\mathrm{reg}}, M_{\mathrm{reg}}$: $+18$; \quad $r_1^{(\ge 3)}, R_1^{(\ge 3)}$: $+18$;
  \item $m_1^{(2)}, M_1^{(2)}$: $+15$; \quad $m_1^{(\ge 3)}, M_1^{(\ge 3)}$: $+36$.
\end{itemize}
Therefore,
\[
  194\, N + 18\bigl(m_{\mathrm{reg}} + M_{\mathrm{reg}} + m_2^{(\ge 2)} + M_2^{(\ge 2)} + r_1^{(\ge 3)} + R_1^{(\ge 3)}\bigr) + 15\bigl(m_1^{(2)} + M_1^{(2)}\bigr) + 36\bigl(m_1^{(\ge 3)} + M_1^{(\ge 3)}\bigr) \le 126\, r.
\]
Dropping the nonnegative slack terms and dividing by $2$ gives $97\, N \le 63\, r$, so $\ncrk_F(L) = \ncrk(L) \le \frac{160}{97}\, r$ and $\alpha_F(4) \le \frac{160}{97}$.

For $m \ge 5$,~\cite[Lemma~2.1]{Tom26c} gives $\alpha_F(m) \le \alpha_{\overline{F}}(m)$ and~\cite[Lemma~3.1(2)]{Tom26c} over $\overline{F}$ gives $\alpha_{\overline{F}}(m) \le 1 + \frac{1}{2}\alpha_{\overline{F}}(m - 1)$. Induction from $\alpha_{\overline{F}}(4) \le 2 - \frac{34}{97}$ yields $\alpha_F(m) \le 2 - \frac{34}{97 \cdot 2^{m - 4}}$; the lower bound $2 - 1/\lceil m/2 \rceil$ is~\cite[Theorem~1.4(4)]{Tom26c}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:alpha4}(2)]
Over every field $F$, $M_{F, 4}(r) \ge M_{F, 3}(r) = \lfloor \frac{3}{2} r \rfloor$ by~\cite[Theorem~1.4(2)]{Tom26c}. For $0 \le r \le 5$, $M(r) = \lfloor \frac{3}{2} r \rfloor$ by~\cite[Theorem~1.2(1)]{Tom26c}. For $r = 6$ and $r = 12$, part~(1) gives $M_{F, 4}(6) \le \lfloor \frac{160}{97} \cdot 6 \rfloor = 9$ and $M_{F, 4}(12) \le \lfloor \frac{160}{97} \cdot 12 \rfloor = 19$. By~\cite[Lemma~2.1]{Tom26c}, we pass to $L_{\overline{F}}$ and handle $r \in \{8, 11, 7\}$ in turn.

\emph{Case $r = 8$.} Suppose $\crk(L_{\overline{F}}) = 8$ and $\ncrk(L_{\overline{F}}) \ge 13$. Then $N \ge 5 > \frac{3}{5} \cdot 8$, so $\dim L_{\overline{F}} = 4$ and $\dim Q = \dim R = 3$. Since $97 \cdot 6 = 582 > 504 = 63 \cdot 8$, part~(1) excludes $N \ge 6$, so $N = 5$. From $2 N \le 3 r_Q, 3 r_R$ and $r_Q + r_R \le 8$, we obtain $r_Q = r_R = 4$. Lemma~\ref{lem:m-comp}(1) at $(d_Q, 0)$ gives $10 \le 3(8 - 4 - 8 + d_Q) = 3(d_Q - 4)$, forcing $d_Q = 8$, and symmetrically $d_R = 8$. Lemma~\ref{lem:t-exp}(2) gives $z_0 = 0$. Bound~\eqref{eq:comp-a} ($5 \le 4 + r_{Q_Q}$) and Lemma~\ref{lem:deg-kcf}(1) give $m_1^{(1)} \ge r_{Q_Q} \ge 1$, and Lemma~\ref{lem:t-exp}(3) gives $r_2 \ge m_2^{(1)} \ge 5 + 4 - 8 = 1$. Since $r_Q = 4$ and $2 m_1^{(1)} + r_2 \ge 3$, we must have $m_1^{(2)} = m_1^{(\ge 3)} = 0$ and $m_1^{(1)} = r_{Q_Q} = 1$. Lemma~\ref{lem:deg-kcf}(3) then yields $2(5) + 3(4) - 6(1) + 9(1) = 25 \le 3(8) = 24$, a contradiction. Thus $M_{F, 4}(8) = 12$.

\emph{Case $r = 11$.} Suppose $\crk(L_{\overline{F}}) = 11$ and $\ncrk(L_{\overline{F}}) \ge 18$. Then $N \ge 7 > \frac{3}{5} \cdot 11$, so $\dim L_{\overline{F}} = 4$ and $\dim Q = \dim R = 3$; moreover $97 \cdot 8 > 63 \cdot 11$, so part~(1) forces $N = 7$. From $2 N \le 3 r_Q, 3 r_R$, up to transposing we have $(r_Q, r_R) \in \{(5, 6), (5, 5)\}$.
\begin{itemize}[leftmargin=2em]
  \item If $(r_Q, r_R) = (5, 6)$, Lemma~\ref{lem:m-comp}(1) at $(d_Q, 0)$ gives $14 \le 3(d_Q - 5)$, so $d_Q \ge 10$; symmetrically at $(d_R, 0)$, $14 \le 3(d_R - 6)$, so $d_R = 11$. As in the case $r = 8$, $z_0 = 0$ by Lemma~\ref{lem:t-exp}(2), $m_1^{(1)} \ge r_{Q_Q} \ge 2$ by~\eqref{eq:comp-a} and Lemma~\ref{lem:deg-kcf}(1), and $r_2 \ge m_2^{(1)} \ge 1$ by Lemma~\ref{lem:t-exp}(3). Because $r_Q = 5$ and $2 m_1^{(1)} + r_2 \ge 5$, we must have $m_1^{(1)} = 2$, $r_2 = m_2^{(1)} = 1$, and all other KCF variables $0$; then $d_Q = 3 + 6 = 9 < 10$, a contradiction.
  \item If $(r_Q, r_R) = (5, 5)$, Lemma~\ref{lem:m-comp}(1) gives $14 \le 3(d_Q - 4)$, so $d_Q, d_R \ge 9$. From Lemma~\ref{lem:t-exp}(2)--(3) we obtain $z_0 \le 11 - d_R \le 2$ and $r_2 \ge m_2^{(1)} \ge 1$, and~\eqref{eq:comp-a} together with Lemma~\ref{lem:deg-kcf}(1) yields $m_1^{(1)} + z_0 \ge r_{Q_Q} \ge 2$. Since $r_Q = 5$ and $r_2 \ge 1$, we have $2 m_1^{(1)} + z_0 \le 4$ and $m_1^{(2)} = m_1^{(\ge 3)} = 0$, as otherwise $r_Q \ge 1 + 3 + (m_1^{(1)} + z_0) \ge 6 > 5$. For $(m_1^{(1)}, z_0) = (2, 0)$, $r_{Q_Q} = 2$ and Lemma~\ref{lem:deg-kcf}(3) gives $2(7) + 3(5) - 6(2) + 9(2) = 35 > 33$; for $(1, 1)$, $r_{Q_Q} = 2$ and Lemma~\ref{lem:deg-kcf}(3) gives $7 \le 5 + 2 + 1 - 2 = 6$; for $(1, 2)$, $r_2 = m_2^{(1)} = 1$ and $m_{\mathrm{reg}} = 0$ give $d_Q = 8 < 9$; for $(0, 2)$, $r_{Q_Q} = 2$ and Lemma~\ref{lem:deg-kcf}(3) gives $7 \le 5 + 2 - 2 = 5$. All four pairs fail.
\end{itemize}
Thus $M_{F, 4}(11) \le 17$.

\emph{Case $r = 7$.} Suppose $\crk(L_{\overline{F}}) = 7$ and $\ncrk(L_{\overline{F}}) \ge 11$. Then $N = 4$ by part~(1), as $97 \cdot 5 > 63 \cdot 7$; moreover $b, c \ge 11 > 7$ and $\dim L_{\overline{F}} = 4$. Write $B = \bigl(\begin{smallmatrix} P & Q \\ R & 0 \end{smallmatrix}\bigr)$ relative to $A = \diag(I_7, 0)$.

First suppose $\dim Q \le 2$ (symmetrically $\dim R \le 2$). By~\cite[Theorem~1.4(1)]{Tom26c}, $r_Q = \ncrk(Q) \ge 4$, so $r_R \le 3$ and $4 \le \ncrk(R) \le \lfloor \frac{3}{2} r_R \rfloor$ forces $r_Q = 4, r_R = 3$. Since $Q(A) = 0$ and $\dim(L_{\overline{F}}/\langle A \rangle) = 3 > \dim Q$, pick $B_0 \in L_{\overline{F}} \setminus \langle A \rangle$ with $Q(B_0) = 0$ and extend $(A, B_0)$ to a basis $(A, B_0, B_1, B_2)$ of $L_{\overline{F}}$, writing $B = s A + t B_0 + x B_1 + y B_2$. Then $Q = Q(x, y)$ has no $t$-term, while $R(t, x, y) = t R^{(t)} + R^{(x, y)}(x, y)$. Conjugating $\{1, \dots, 7\}$ so that the first $d_Q$ basis vectors span $V_Q := \mathrm{span}\{\im Q(x, y)\}$, write $Q = \binom{\widetilde{Q}(x, y)}{0}$ and $R = (\widetilde{R}(t, x, y) \mid R_5(t, x, y))$ into $d_Q$ and $7 - d_Q$ columns. Comparing $t^1$-coefficients in $R Q \equiv 0$ yields $\widetilde{R}^{(t)} \widetilde{Q}(x, y) \equiv 0$; since $\widetilde{R}^{(t)}$ is constant and $\mathrm{span}\{\im \widetilde{Q}\} = \overline{F}^{d_Q}$, we obtain $\widetilde{R}^{(t)} = 0$ on every row of $R$. Hence the entire $d_Q$-column submatrix $\widetilde{R} = \widetilde{R}^{(x, y)}(x, y)$ satisfies $\dim \widetilde{R} \le 2$ and $\widetilde{R} \widetilde{Q} \equiv 0$ in $\overline{F}^{d_Q}$, so $\ncrk(\widetilde{R}) = \crk(\widetilde{R}) \le d_Q - 4$. Covering $R$ by the $7 - d_Q$ columns of $R_5$ and a minimal compression of $\widetilde{R}$ gives $\ncrk(R) \le (7 - d_Q) + (d_Q - 4) = 3 < 4$, a contradiction.

Thus $\dim Q = \dim R = 3$ and $1 \le r_Q \le 4 \le b - 7$, $1 \le r_R \le 4 \le c - 7$, so Lemmas~\ref{lem:m-comp}--\ref{lem:deg-kcf} apply to $Q$ and $R^T$. From $2 N \le 3 r_Q, 3 r_R$, up to transposing we have $(r_Q, r_R) \in \{(3, 4), (3, 3)\}$.
\begin{itemize}[leftmargin=2em]
  \item If $(r_Q, r_R) = (3, 4)$, Lemma~\ref{lem:m-comp}(1) at $(d_R, 0)$ (for $R^T$) gives $8 \le 3(7 - 3 - 8 + d_R) = 3(d_R - 4)$, so $d_R = 7$. Again $z_0 = 0$ for $Q$ by Lemma~\ref{lem:t-exp}(2), and~\eqref{eq:comp-a} with Lemma~\ref{lem:deg-kcf}(1) forces $m_1^{(1)} \ge r_{Q_Q} \ge 1$; since $r_Q = 3$, we have $m_1^{(1)} = r_{Q_Q} = 1$ and $m_1^{(2)} = 0$. Lemma~\ref{lem:deg-kcf}(3) then yields $2(4) + 3(4) - 6(1) + 9(1) = 23 > 21$, a contradiction.
  \item Assume $(r_Q, r_R) = (3, 3)$ and $\ncrk(Q) = \ncrk(R) = 4$. Theorem~1.4(3) of~\cite{Tom26c} and Lemma~\ref{lem:m-comp}(1) at $(d_Q, 0)$ give $d_Q, d_R \in \{5, 6\}$. Bound~\eqref{eq:comp-a} and Lemma~\ref{lem:deg-kcf}(1),~(3) give $m_1^{(2)} = m_1^{(\ge 3)} = 0$ and
  \[
    1 \le r_{Q_Q} \le \min\bigl(m_1^{(1)} + z_0,\; 2 m_1^{(1)} + z_0 - 1\bigr).
  \]
  We also have $r_Q = m_{\mathrm{reg}} + r_2 + 2 m_1^{(1)} + z_0 = 3$ and $d_Q - r_Q = m_{\mathrm{reg}} + r_2 + m_2^{(1)} + m_2^{(\ge 2)} + m_1^{(1)} \in \{2, 3\}$. If $m_1^{(1)} = 0$, then $z_0 \ge 2$ forces $z_0 = 2, r_2 = m_2^{(1)} = 1, r_{Q_Q} = 1$ (type $Q_a$). If $m_1^{(1)} = 1$, then $z_0 = 0, r_{Q_Q} = 1$ and $m_{\mathrm{reg}} + r_2 = 1$ leave only $m_{\mathrm{reg}} = 1$ (type $Q_b$) and $r_2 = m_2^{(1)} = 1$ (type $Q_c$). We eliminate all three types:

  \emph{Type $Q_a$ ($r_2 = m_2^{(1)} = 1, z_0 = 2, r_{Q_Q} = 1, d_Q = 5$).} Here $R_Q = \bigl(\begin{smallmatrix} x & 0 & 0 \\ y & 0 & 0 \end{smallmatrix}\bigr)$ (rows $\{4, 5\}$, rows $\{6, 7\}$ zero) and $Q_Q(x, y)$ is supported on rows $\{2, 3\}$ with $\dim Q_Q \le 2$ and $\crk(Q_Q) = 1$, so $\ncrk(Q_Q) = 1$ by~\cite[Theorem~1.4(1)]{Tom26c}.
  \begin{itemize}[leftmargin=1.5em]
    \item If $Q_Q$ admits a $(1, 0)$-compression, conjugating $\{2, 3\}$ zeroes row $3$ of $Q_Q$ while leaving some column (say column $4$) with $q_{2, 4} \not\equiv 0$. Then $R_Q P_Q Q_Q \equiv 0$ gives $p_{12} \equiv 0$. Expanding the vanishing $4 \times 4$ minor of $Q$ on rows $\{1, 2, 3, 4\}$ and columns $\{1, 2, 3, 4\}$ along row $4$ and column $4$ yields $-x\, q_{2, 4}\, p_{13}\, p_{32} \equiv 0$. Thus $p_{32} \equiv 0$ or $p_{13} \equiv 0$. If $p_{32} \equiv 0$, then row $2$ and columns $\{1, 3\}$ form a $(1, 2)$-compression of $Q$ of size $3 < 4$ covering all columns of $Q_Q$. If $p_{13} \equiv 0$, then rows $\{2, 3\}$ and column $1$ form a $(2, 1)$-compression of size $3 < 4$. Both are impossible.
    \item If $Q_Q$ admits a $(0, 1)$-compression, column operations on columns $> 3$ reduce $Q_Q$ to a single nonzero column in column $4$. Then columns $\{2, 3, 4\}$ of $Q$ vanish outside rows $\{1, 2, 3\}$ and form a $3 \times 3$ submatrix $Q_0$ on rows $\{1, 2, 3\}$. Expanding the vanishing $4 \times 4$ minor on rows and columns $\{1, 2, 3, 4\}$ along row $4$ gives $-x \det(Q_0) \equiv 0$, so $\crk(Q_0) \le 2$; from $4 = \ncrk(Q) \le 1 + \ncrk(Q_0)$, $Q_0$ is full $\Alt_3$. Restricting $R Q \equiv 0$ to columns $\{2, 3, 4\}$ forces every row of $R$ in columns $\{1, 2, 3\}$ to be a scalar multiple of the unique linear left syzygy $k_0^T$ of $Q_0$ (\cite[Lemma~3.2]{Tom26c}). Row operations on $R$ confine columns $\{1, 2, 3\}$ to row $1$, which must be nonzero there since $d_R \ge 5$. On rows $\{2, \dots, c - 7\}$ of $R$, columns $\{1, 2, 3\}$ vanish, so $R Q \equiv 0$ on column $1$ reduces to $R_{\{4, 5\}}(t, x, y)\binom{x}{y} \equiv 0$. Extracting $t^1$- and $t^0$-coefficients forces every row of $R_{\{4, 5\}}$ on rows $\{2, \dots, c - 7\}$ to be a constant multiple of $(y, -x)$. Row operations on $\{2, \dots, c - 7\}$ confine columns $\{4, 5\}$ to row $2$, leaving rows $\{3, \dots, c - 7\}$ supported in columns $\{6, 7\}$ (submatrix $R_{33}$). If row $2$ vanishes in columns $\{4, 5\}$, row $1$ and columns $\{6, 7\}$ give $\ncrk(R) \le 3 < 4$; otherwise block upper-triangularity yields $3 = r_R \ge 1 + 1 + \crk(R_{33})$, so $\crk(R_{33}) \le 1$ and $\ncrk(R) \le 1 + 1 + 1 = 3 < 4$, a contradiction.
  \end{itemize}

  \emph{Type $Q_b$ ($m_{\mathrm{reg}} = 1, m_1^{(1)} = 1, r_{Q_Q} = 1, d_Q = 5$).} Here $R_Q = \bigl(\begin{smallmatrix} \ell(x, y) & 0 & 0 \\ 0 & x & y \end{smallmatrix}\bigr)$ ($\ell \not\equiv 0$, rows $\{4, 5\}$, rows $\{6, 7\}$ zero) and column operations reduce $Q_Q$ to $(0, -y, x)^T$ in column $4$. From $R_Q P_Q Q_Q \equiv 0$ on row $4$, $(p_{12}, p_{13}) = \gamma(x, y)$. Conjugating $\{1, \dots, 7\}$ to subtract $\gamma$ times row $5$ from row $1$ (preserving $A, R Q \equiv 0, R P Q \equiv 0$) zeroes $(p_{12}, p_{13})$ without altering column $4$. Then $Q$ is block lower-triangular on rows $\{1, 4\}$ (column $1$: $u := (t + p_{11}, \ell)^T$, rank $1$) and rows $\{2, 3, 5\}$ (columns $\{2, 3, 4\}$: $Q_0$, rank $\le 2$ and $\ncrk(Q_0) = 3$, hence full $\Alt_3$). Restricting $R Q \equiv 0$ to columns $\{2, 3, 4\}$ confines columns $\{2, 3, 5\}$ of $R$ to row $1$, which is nonzero there because $d_R \ge 5$. On rows $\{2, \dots, c - 7\}$ of $R$, $R Q \equiv 0$ on column $1$ reduces to $R_{\{1, 4\}} u \equiv 0$; since $t$ does not appear in $\ell$, the entries of $u$ are linearly independent, so row operations on $\{2, \dots, c - 7\}$ confine columns $\{1, 4\}$ to row $2$, leaving rows $\{3, \dots, c - 7\}$ supported in columns $\{6, 7\}$ (submatrix $R_{33}$). As in type $Q_a$, either row $2$ vanishes in $\{1, 4\}$, which gives $\ncrk(R) \le 3$, or block upper-triangularity forces $\crk(R_{33}) \le 1$, which also gives $\ncrk(R) \le 3$, a contradiction.

  \emph{Type $Q_c$ ($r_2 = m_2^{(1)} = 1, m_1^{(1)} = 1, r_{Q_Q} = 1, d_Q = 6$).} Having eliminated $Q_a$ and $Q_b$ for both $Q$ and $R^T$, both have type $Q_c$ and $d_Q = d_R = 6$. In $Q$, $R_Q = \bigl(\begin{smallmatrix} x & 0 & 0 \\ y & 0 & 0 \\ 0 & x & y \end{smallmatrix}\bigr)$ (rows $\{4, 5, 6\}$, row $7$ zero) and $Q_Q$ reduces to $(0, -y, x)^T$ in column $4$. From $R_Q P_Q Q_Q \equiv 0$ on rows $\{4, 5\}$, $(p_{12}, p_{13}) = \gamma(x, y)$; conjugating $\{1, \dots, 7\}$ to subtract $\gamma$ times row $6$ from row $1$ zeroes $(p_{12}, p_{13})$ without altering column $4$. Thus $Q$ is block lower-triangular with top-left $k_1 := (t + p_{11}(x, y), x, y)^T$ (rows $\{1, 4, 5\}$, column $1$) and bottom-right $Q_0$ (rows $\{2, 3, 6\}$, columns $\{2, 3, 4\}$, full $\Alt_3$), plus row $7$ zero. Replace $t$ by $t' := t + p_{11}(x, y)$ so $k_1 = (t', x, y)^T$. As in $Q_b$, $R Q \equiv 0$ on columns $\{2, 3, 4\}$ confines columns $\{2, 3, 6\}$ of $R$ to row $1$ (nonzero there since $d_R = 6$). Let $R_{\mathrm{rem}} = [R_{22} \mid \mathbf{r}_{23}]$ be rows $\{2, \dots, c - 7\}$ of $R$ on columns $\{1, 4, 5\}$ and $\{7\}$. On column $1$ of $Q$ (supported in rows $\{1, 4, 5\}$ with entries $k_1$, and $0$ on row $7$), $R Q \equiv 0$ gives $R_{22} k_1 \equiv 0$. Block upper-triangularity yields $\crk(R_{\mathrm{rem}}) \le r_R - 1 = 2$, and $4 = \ncrk(R) \le 1 + \ncrk(R_{\mathrm{rem}})$ gives $\ncrk(R_{\mathrm{rem}}) = 3$; hence $R_{\mathrm{rem}}$ is full $\Alt_3$ in $3$ linearly independent combinations of $\{1, 4, 5, 7\}$, with a $1$-dimensional constant right kernel spanned by $v_0 \in \overline{F}^4 \setminus \{0\}$. We must have $v_{0, 4} \neq 0$: otherwise $R_{22}$ has a nonzero constant right kernel vector $\tilde{v}_0 \in \overline{F}^3$, so a $\GL_3$ column change $W$ on $\{1, 4, 5\}$ gives $R_{22} W = [M_{3 \times 2} \mid 0]$ where $M_{3 \times 2}$ (two linearly independent columns of $\Alt_3$) has trivial linear right kernel by~\cite[Lemma~3.2]{Tom26c}, contradicting $M_{3 \times 2}(W^{-1} k_1)_{\{1, 2\}} \equiv 0$. Conjugating $\{1, 4, 5, 7\}$ by $e_7 \mapsto e_7 + c_1 e_1 + c_4 e_4 + c_5 e_5$ (preserving $Q$, whose row $7$ vanishes) zeroes $\mathbf{r}_{23}$, leaving $R_{22}$ full $\Alt_3$ on columns $\{1, 4, 5\}$ with $R_{22} k_1 \equiv 0$. Performing row operations on rows $\{2, \dots, c - 7\}$ of $R$ isolates $R_{22}$ in rows $\{2, 3, 4\}$ (with rows $\{5, \dots, c - 7\}$ of $R$ identically zero) and writes the $3 \times 3$ block as $M \Alt_3(k_1) N$ ($M, N \in \GL_3$). From $R_{22} k_1 \equiv 0$, $N k_1 = \lambda k_1$, hence $N = \lambda I_3$ since $k_1 = (t', x, y)^T$ has linearly independent entries; thus row operations on $\{2, 3, 4\}$ align $R_{22} = \Alt_3(k_1)$ without modifying $\{1, 4, 5, 7\}$. Applying the $\GL_3$-alignment of~\cite[Theorem~1.4(4)]{Tom26c} on $\{2, 3, 6\}$ aligns $Q_0$ with $\Alt_3(k_1)$ (up to column operations on $\{2, 3, 4\}$) without modifying $\{1, 4, 5, 7\}$, $k_1$, or $R_{22}$; then $R Q \equiv 0$ on columns $\{2, 3, 4\}$ forces row $1$ of $R$ in columns $\{2, 3, 6\}$ to equal $\gamma k_1^T$ ($\gamma \neq 0$). Extracting rows $\{2, 3, 4\}$ of $R$ and columns $\{2, 3, 4\}$ of $Q$ from $R P Q \equiv 0$ yields $\Alt_3(k_1)\, P_{\{1, 4, 5\}, \{2, 3, 6\}}\, \Alt_3(k_1) \equiv 0$. Since $\{1, 4, 5\} \cap \{2, 3, 6\} = \emptyset$, we have $P_{\{1, 4, 5\}, \{2, 3, 6\}}(A) = 0$, so its entries are linear forms in $(t', x, y)$ alone and~\cite[Theorem~1.4(4)]{Tom26c} yields $P_{\{1, 4, 5\}, \{2, 3, 6\}} = \mathbf{a}' k_1^T + k_1 \mathbf{w}^T$. Subtracting multiples of column $1$ of $Q$ (equal to $k_1$ in rows $\{1, 4, 5\}$ and $0$ in rows $\{7, \dots, c\}$) from columns $\{2, 3, 6\}$ eliminates $k_1 \mathbf{w}^T$, and subtracting multiples of row $1$ of $R$ (equal to $\gamma k_1^T$ in columns $\{2, 3, 6\}$ and $0$ in columns $\{8, \dots, b\}$) from rows $\{1, 4, 5\}$ eliminates $\mathbf{a}' k_1^T$. Taking rows $\{2, 3, 6\}$, row $7$, row $1$ of $R$, columns $\{1, 4, 5\}$, column $7$, and column $1$ of $Q$ yields a $(5, 5)$-compression of $L_{\overline{F}}$ of size $10 < 11$, a contradiction.
\end{itemize}
Therefore $M_{F, 4}(7) = 10$.
\end{proof}

\begin{table}[htb]
\centering
\small
\caption{Comparison of exact values and upper bounds for $M_{F, 4}(r)$ ($\dim_F L \le 4$) and unconstrained $M(r)$ ($H_{12}^*(r)$ from Theorem~\ref{thm:rigidity-m9-m10}) for $0 \le r \le 12$.}\label{tab:small-m4}
\smallskip
\begin{tabular}{@{}rcccc@{}}
\toprule
$r$ & $\lfloor \frac{3}{2} r \rfloor$ & $M_{F, 4}(r)$ & $M(r)$ & $H_{12}^*(r)$ \\
\midrule
$0..5$ & $0,1,3,4,6,7$ & $0,1,3,4,6,7$ & $0,1,3,4,6,7$ & $0,1,3,4,6,7$ \\
$6$  & $9$  & $9$  & $10$ & $10$ \\
$7$  & $10$ & $10$ & $11$ & $11$ \\
$8$  & $12$ & $12$ & $13$ & $13$ \\
$9$  & $13$ & $\in [13, 14]$ & $14$ & $14$ \\
$10$ & $15$ & $\in [15, 16]$ & $16$ & $16$ \\
$11$ & $16$ & $\in [16, 17]$ & $\in [17, 18]$ & $18$ \\
$12$ & $18$ & $\in [18, 19]$ & $\in [20, 21]$ & $21$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Rank-\texorpdfstring{$4$}{4} Rigidity and Exact Bounds \texorpdfstring{$M(9) = 14$}{M(9) = 14}, \texorpdfstring{$M(10) = 16$}{M(10) = 16}}\label{sec:rigidity}

This section contains the proof of Theorem~\ref{thm:rigidity-m9-m10}: dimension rigidity at rank~$4$ comes first, and $M(9)$ and $M(10)$ are then determined from it, over every field.

\begin{proof}[Proof of Theorem~\ref{thm:rigidity-m9-m10}(1)]
We first show that every subspace $Q_0 \subseteq \Mat_{c_0 \times 6}(\overline{F})$ ($c_0 \ge 6$) with $\crk(Q_0) = 4$ and $\ncrk(Q_0) = 6$ satisfies $d(Q_0) = 6$. If $c_0 = 6$, then $6 = \ncrk(Q_0) \le d(Q_0) \le 6$ is immediate; assume $c_0 \ge 7$. Pick $A \in Q_0$ of rank $4$, put $A = \diag(I_4, 0)$, and by~\cite[Lemma~3.1]{Tom26c} write every $X \in Q_0$ as $X = \bigl(\begin{smallmatrix} P_Q(X) & Q_Q(X) \\ R_Q(X) & 0 \end{smallmatrix}\bigr)$, where $Q_Q$ has size $4 \times 2$, $R_Q$ has size $(c_0 - 4) \times 4$ ($c_0 - 4 \ge 3$), $R_Q Q_Q \equiv 0$, and $R_Q P_Q Q_Q \equiv 0$. Since $Q_Q$ has $2$ columns and $M(1) = 1$, the bound $6 = \ncrk(Q_0) \le 4 + \min(\ncrk(Q_Q), \ncrk(R_Q))$ forces $\crk(Q_Q) = 2$ and hence $\crk(R_Q) = 2$. Classify $R_Q$ by the rank-$2$ classification~\cite{AL80,EH88,dSP15} (as in~\cite[Lemma~3.4]{Tom26c}), noting that Types $(2, 0)$, $(0, 2)$, and $(1, 1)$ cover every rank-$2$ space with $\ncrk(R_Q) \le 2$, while Type~4 corresponds to $\ncrk(R_Q) = 3$:
\begin{itemize}[leftmargin=2em]
  \item \emph{Type $(2, 0)$.} Here $\dim \mathrm{span}\{\im R_Q\} \le 2$, so $6 = \ncrk(Q_0) \le d(Q_0) \le 4 + 2 = 6$.
  \item \emph{Type $(0, 2)$ and Type $(1, 1)$.} Neither argument in~\cite[Lemma~3.4(2)--(3)]{Tom26c} restricts the row count $c_0 - 4$. Consequently, Type $(0, 2)$ yields a $(2, 2)$-compression of $Q_0$ of size $4 < 6$, and Type $(1, 1)$ yields a compression of size at most $5 < 6$ in all three cases $d_0 \in \{0, 1, 2\}$ for the primitive signed-$2 \times 2$-minors vector of $Q_{Q, 2}$. Both are impossible.
  \item \emph{Type~4 ($\ncrk(R_Q) = 3$, full $\Alt_3$).} After row operations on $\{5, \dots, c_0\}$ and conjugation on $\{1, \dots, 4\}$, $R_Q$ equals $\Alt_3(u, s, t)$ in rows $\{5, 6, 7\}$ and columns $\{1, 2, 3\}$ and vanishes elsewhere, for linearly independent $u, s, t \in Q_0^\vee$. Put $k := (s, t, -u)^T$. From $R_Q Q_Q \equiv 0$ and~\cite[Lemma~3.2]{Tom26c}, every column of $Q_Q$ in rows $\{1, 2, 3\}$ is a scalar multiple of $k$. Rows $\{1, 2, 3\}$ of $Q_Q$ cannot vanish identically, because otherwise $Q_Q$ lives solely in row $4$, contradicting $\crk(Q_Q) = 2$. Column operations on $\{5, 6\}$ therefore put column $5$ into $(k^T, q_{4, 5})^T$ and column $6$ into $(0, 0, 0, q_{4, 6})^T$ with $q_{4, 6} \not\equiv 0$. Extracting rows $\{5, 6, 7\}$ and column $6$ of $R_Q P_Q Q_Q \equiv 0$ yields $\Alt_3(u, s, t)\, p_{14}\, q_{4, 6} \equiv 0$, where $p_{14}$ is rows $\{1, 2, 3\}$ of column $4$ of $P_Q$; hence $\Alt_3(u, s, t)\, p_{14} \equiv 0$ and $p_{14} = \gamma k$ ($\gamma \in \overline{F}$) by~\cite[Lemma~3.2]{Tom26c}. Subtracting $\gamma$ times column $5$ from column $4$ zeroes $p_{14}$ without altering rows $\{5, \dots, c_0\}$; then columns $\{1, 2, 3, 5\}$ and row $4$ form a $(1, 4)$-compression of $Q_0$ of size $5 < 6$, a contradiction.
\end{itemize}
Thus $d(Q_0) = 6$, and symmetrically every $Q_0 \subseteq \Mat_{6 \times b_0}(\overline{F})$ with $\crk(Q_0) = 4, \ncrk(Q_0) = 6$ has $d^{\mathrm{row}}(Q_0) = 6$.

Now let $Q \subseteq \Mat_{c \times b}(\overline{F})$ be arbitrary with $\crk(Q) = 4$ and $\ncrk(Q) = 6$, and let $(p, q)$ be any minimal compression of $Q$ ($p + q = 6$), writing $Q = \bigl(\begin{smallmatrix} Q_{11} & Q_{12} \\ Q_{21} & 0 \end{smallmatrix}\bigr)$. By minimality, $\ncrk(Q_{12}) = p$ and $\ncrk(Q_{21}) = q$, and comparing ranks in the block-triangular form shows $\crk(Q_{12}) + \crk(Q_{21}) \le 4$:
\begin{itemize}[leftmargin=2em]
  \item \emph{Case $(p, q) = (1, 5)$.} Here $\crk(Q_{12}) = 1$, and since $\ncrk(Q_{21}) = 5 > M(3) = 4$, we get $\crk(Q_{21}) \ge 4$; then $1 + 4 > 4$ contradicts $\crk(Q_{12}) + \crk(Q_{21}) \le 4$.
  \item \emph{Case $(p, q) = (2, 4)$.} Here $\crk(Q_{12}) = 2$, and since $\ncrk(Q_{21}) = 4 > M(2) = 3$, we get $\crk(Q_{21}) \ge 3$; then $2 + 3 > 4$ contradicts $\crk(Q_{12}) + \crk(Q_{21}) \le 4$.
  \item \emph{Cases $(p, q) = (4, 2)$ and $(5, 1)$.} These two cases are excluded by transposing.
  \item \emph{Case $(p, q) = (3, 3)$.} Since $\ncrk(Q_{12}) = \ncrk(Q_{21}) = 3 > M(1)$, we get $\crk(Q_{12}) = \crk(Q_{21}) = 2$, so both $Q_{12}$ and $Q_{21}$ are full $\Alt_3$ in $3 \times 3$ blocks. Since $Q_{11}$ lies inside the $3$ rows of $Q_{12}$ and $3$ columns of $Q_{21}$, we obtain $d_Q \le 3 + 3 = 6$ and $d_Q^{\mathrm{row}} \le 3 + 3 = 6$.
  \item \emph{Cases $(p, q) = (0, 6)$ and $(6, 0)$.} For $(0, 6)$, deleting zero columns yields $Q_0 \subseteq \Mat_{c \times 6}(\overline{F})$, so $d_Q^{\mathrm{row}} = 6$ and the first half gives $d_Q = 6$. The case $(6, 0)$ follows symmetrically.
\end{itemize}
Hence $d_Q = d_Q^{\mathrm{row}} = 6$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rigidity-m9-m10}(2)]
By~\cite[Theorem~1.1(3)]{Tom26c}, the lower bounds $M(9) \ge 14$ and $M(10) \ge 16$ hold over every field using the direct sums in independent variables $X(2, 5) \oplus \Alt_3 \oplus E_{11}$ and $X(2, 5) \oplus \Alt_3^{\oplus 2}$. By~\cite[Lemma~2.1]{Tom26c}, we pass to $L_{\overline{F}}$.

\emph{Proof of $M(9) \le 14$.} Suppose $\crk(L_{\overline{F}}) = 9$ and $\ncrk(L_{\overline{F}}) \ge 15$, so $b, c \ge 15 > 9$. Put $A = \diag(I_9, 0)$ and $B = \bigl(\begin{smallmatrix} P & Q \\ R & 0 \end{smallmatrix}\bigr)$. Then $r_Q + r_R \le 9$ and $\ncrk(Q), \ncrk(R) \ge 6$; since $M(3) = 4 < 6$, we must have $r_Q, r_R \ge 4$. Up to transposing, $r_Q = 4$ and $\ncrk(Q) = 6$. By part~(1), $d_Q = 6$, so $V_Q \subseteq \overline{F}^9$ has dimension $6$. Deleting the $3$ columns of $R$ outside $V_Q$ yields $\overline{R}$ on $6$ columns with $\overline{R} Q \equiv 0$ inside $V_Q \cong \overline{F}^6$, $\ncrk(\overline{R}) \ge 6 - 3 = 3$, and $\crk(\overline{R}) \le 6 - 4 = 2$. Thus $\overline{R}$ is full $\Alt_3$ on $3$ coordinates of $V_Q$. By~\cite[Lemma~3.2]{Tom26c}, $\overline{R} Q \equiv 0$ forces those $3$ rows of $Q$ to have $\ncrk \le 1$, and the remaining $3$ rows of $Q$ inside $V_Q$ have $\ncrk \le 3$; hence $\ncrk(Q) \le 4 < 6$, a contradiction. Thus $M(9) = 14$.

\emph{Proof of $M(10) \le 16$.} Suppose $\crk(L_{\overline{F}}) = 10$ and $\ncrk(L_{\overline{F}}) \ge 17$, so $b, c \ge 17 > 10$. Write $A = \diag(I_{10}, 0)$ and $B = \bigl(\begin{smallmatrix} P & Q \\ R & 0 \end{smallmatrix}\bigr)$. Then $r_Q + r_R \le 10$ and $\ncrk(Q), \ncrk(R) \ge 7$; since $M(4) = 6 < 7$ and $M(5) = 7$, we get $r_Q = r_R = 5$ and $\ncrk(Q) = \ncrk(R) = 7$.

First, $d_Q = d_R = 10$. Put $e := 10 - d_R \in \{0, 1, 2, 3\}$. Projecting $Q$ modulo $W_R^\perp$ gives $\overline{Q}$ with $\crk(\overline{Q}) = 5 - e$ and $7 \le e + \ncrk(\overline{Q}) \le e + M(5 - e)$. This fails for $e = 3$, since $3 + M(2) = 6$, and for $e = 2$, since $2 + M(3) = 6$. If $e = 1$, then $\crk(\overline{Q}) = 4$ and $\ncrk(\overline{Q}) = 6$, so part~(1) gives $d(\overline{Q}) = 6$. Combined with $7 = \ncrk(Q) \le d_Q \le 1 + 6 = 7$, this forces $d_Q = 7$ and $e_Q := 10 - d_Q = 3$, contradicting the symmetric $e_Q = 3$ elimination on $R$. Thus $d_R = d_Q = 10$.

Second, every minimal compression of $Q$ equals $(0, 7)$. Let $(p, q)$ be any minimal compression of $Q$ ($p + q = 7$), writing $Q = \bigl(\begin{smallmatrix} Q_{11} & Q_{12} \\ Q_{21} & 0 \end{smallmatrix}\bigr)$ and $R = \begin{pmatrix} R_1 & R_2 \end{pmatrix}$ ($p$ and $10 - p$ columns). By minimality, $\ncrk(Q_{12}) = p$ and $\ncrk(Q_{21}) = q$; moreover, $\crk(Q_{12}) + \crk(Q_{21}) \le 5$ and $R_1 Q_{12} \equiv 0$ in $\overline{F}^p$:
\begin{itemize}[leftmargin=2em]
  \item \emph{Case $(p, q) = (7, 0)$.} Then $d_Q \le 7 < 10$, which is impossible.
  \item \emph{Case $(p, q) = (6, 1)$.} Since $\ncrk(Q_{12}) = 6 > M(3)$, we obtain $\crk(Q_{12}) = 4$ and $\crk(R_1) \le 2$. If $\ncrk(R_1) \le 2$, then $\ncrk(R) \le 2 + 4 = 6 < 7$. If $\ncrk(R_1) = 3$, then $R_1 = \Alt_3$ on $3$ rows of $Q_{12}$, and~\cite[Lemma~3.2]{Tom26c} gives $\ncrk(Q_{12}) \le 1 + 3 = 4 < 6$. Both cases fail.
  \item \emph{Cases $(p, q) = (5, 2)$ and $(2, 5)$.} In both cases, $\crk(Q_{12}) + \crk(Q_{21}) \ge 4 + 2 = 6 > 5$, a contradiction.
  \item \emph{Case $(p, q) = (4, 3)$.} Here $\crk(Q_{12}) \ge 3$ and $\crk(Q_{21}) \ge 2$ force $Q_{21} = \Alt_3$, so $d_Q \le 4 + 3 = 7 < 10$, a contradiction.
  \item \emph{Case $(p, q) = (3, 4)$.} Here $\crk(Q_{12}) \ge 2$ and $\crk(Q_{21}) \ge 3$ force $Q_{12} = \Alt_3$ and $\crk(Q_{21}) = 3$. By~\cite[Lemma~3.2]{Tom26c}, row operations on $R$ confine $R_1$ to row $1$, leaving rows $\{2, \dots, c - 10\}$ equal to $[0 \mid R_{22}]$ on the last $7$ columns. Then $R_{22} Q_{21} \equiv 0$ in $\overline{F}^7$ gives $\crk(R_{22}) \le 4$, and $7 = \ncrk(R) \le 1 + \ncrk(R_{22})$ forces $\crk(R_{22}) = 4$ and $\ncrk(R_{22}) = 6$. By part~(1), $d^{\mathrm{row}}(R_{22}) = 6$, so $R_{22}$ vanishes on at least one of the $7$ coordinates (say coordinate $10$) and lives on the remaining $6$-dimensional subspace $W_6$. Deleting row $10$ of $Q_{21}$ produces $\overline{Q}_{21}$ satisfying $R_{22} \overline{Q}_{21} \equiv 0$ in $W_6$, so $\crk(\overline{Q}_{21}) \le 2$; in addition, $4 = \ncrk(Q_{21}) \le 1 + \ncrk(\overline{Q}_{21})$ gives $\ncrk(\overline{Q}_{21}) = 3$. Hence $\overline{Q}_{21}$ is full $\Alt_3$ on $3$ coordinates of $W_6$ and vanishes on the other $3$ coordinates of $W_6$; thus $Q_{21}$ also vanishes on those $3$ rows, so $d_Q \le 3 + 4 = 7 < 10$, a contradiction.
  \item \emph{Case $(p, q) = (1, 6)$.} Here $\crk(Q_{12}) = 1$ and $\ncrk(Q_{21}) = 6$ force $\crk(Q_{21}) = 4$; part~(1) then yields $d(Q_{21}) = 6$ and $d_Q \le 1 + 6 = 7 < 10$, a contradiction.
\end{itemize}
Thus $(0, 7)$ is the unique minimal compression of $Q$; in particular, no compression of size at most $7$ has $p \ge 1$.

Third, delete zero columns of $Q$ to obtain $Q_0 \subseteq \Mat_{10 \times 7}(\overline{F})$ with $\crk(Q_0) = 5$, $\ncrk(Q_0) = 7$, $d(Q_0) = 10$, and no compression of size $\le 7$ with $p \ge 1$. Pick $A' \in Q_0$ of rank $5$, put $A' = \diag(I_5, 0)$, and write $X = \bigl(\begin{smallmatrix} P_Q & Q_Q \\ R_Q & 0 \end{smallmatrix}\bigr)$, where $Q_Q$ has size $5 \times 2$, $R_Q$ has size $5 \times 5$, $R_Q Q_Q \equiv 0$, and $R_Q P_Q Q_Q \equiv 0$. From $7 \le 5 + \min(\ncrk(Q_Q), \ncrk(R_Q))$, we get $\crk(Q_Q) = 2$ and $\crk(R_Q) \in \{2, 3\}$.

Suppose $\crk(R_Q) = 2$. If $\ncrk(R_Q) = 2$, a minimal $(p_R, q_R)$-compression of $R_Q$ together with rows $\{1, \dots, 5\}$ gives a $(5 + p_R, q_R)$-compression of $Q_0$ of size $7$ with $p \ge 5 \ge 1$, contradicting the uniqueness of $(0, 7)$. If $\ncrk(R_Q) = 3$, then $R_Q$ is full $\Alt_3$, so $\dim \mathrm{span}\{\im R_Q\} = 3$ and $d(Q_0) \le 8 < 10$, which is impossible.

Assume $\crk(R_Q) = 3$, so $3 \le \ncrk(R_Q) \le M(3) = 4$, and let $(p_R, q_R)$ be a minimal compression of $R_Q$:
\begin{itemize}[leftmargin=2em]
  \item \emph{Case $q_R = 0$.} Then $\dim \mathrm{span}\{\im R_Q\} \le p_R \le 4 < 5$, which gives $d(Q_0) \le 9 < 10$, a contradiction.
  \item \emph{Case $(p_R, q_R) = (0, 3)$.} Here $R_Q = [R_{Q,1} \mid 0]$ ($5 \times 3$, generically injective) forces $Q_{Q,1} \equiv 0$, $Q_{Q,2}$ invertible $2 \times 2$, and $P_{Q,12} \equiv 0$; hence $Q_0$ has a $(2, 3)$-compression of size $5 < 7$, a contradiction.
  \item \emph{Case $(p_R, q_R) = (0, 4)$.} Here $R_Q = [R_{Q,1} \mid 0]$ ($5 \times 4$, $\crk(R_{Q,1}) = 3$). Then $\ker(R_{Q,1})$ is $1$-dimensional over $\overline{F}(Q_0)$, generated by a primitive homogeneous polynomial vector $k_0 \in \overline{F}[Q_0]_{d_0}^4$ (the $\gcd$-reduced vector of signed $3 \times 3$ minors of $3$ independent rows of $R_{Q,1}$). Write $Q_Q = \binom{Q_{Q,1}}{q_5}$ ($4 \times 2$ and $1 \times 2$). Because $\crk(Q_Q) = 2$ and $q_5$ has $1$ row, $Q_{Q,1} \not\equiv 0$; picking a nonzero column $w \in \overline{F}[Q_0]_1^4 \cap \ker(R_{Q,1})$ forces $d_0 \in \{0, 1\}$. If $d_0 = 0$, $k_0 \in \overline{F}^4 \setminus \{0\}$ is constant, so conjugation on $\{1, \dots, 4\}$ zeroes column $4$ of $R_{Q,1}$, contradicting minimality of $(0, 4)$. Thus $d_0 = 1$, so every vector in $\overline{F}[Q_0]_1^4 \cap \ker(R_{Q,1})$ is a scalar multiple of $k_0$. Scalar column operations on $\{6, 7\}$ put column $6$ of $Q_{Q,1}$ into $k_0$ and column $7$ of $Q_{Q,1}$ into $0$, with $q_{5, 7} \not\equiv 0$. Extracting column $7$ of $R_Q P_Q Q_Q \equiv 0$ gives $R_{Q,1} p_{15} q_{5, 7} \equiv 0$, hence $R_{Q,1} p_{15} \equiv 0$, where $p_{15}$ is rows $\{1, \dots, 4\}$ of column $5$ of $P_Q$; thus $p_{15} = \gamma k_0$ ($\gamma \in \overline{F}$). Subtracting $\gamma$ times column $6$ from column $5$ zeroes $p_{15}$ without altering rows $\{6, \dots, 10\}$; columns $\{1, 2, 3, 4, 6\}$ and row $5$ then form a $(1, 5)$-compression of size $6 < 7$, a contradiction.
  \item \emph{Case $(p_R, q_R) = (1, 3)$.} Here $R_Q = \bigl(\begin{smallmatrix} r_1 & r_2 \\ R_{21} & 0 \end{smallmatrix}\bigr)$ with $\ncrk(R_{21}) = 3$. If $\crk(R_{21}) = 2$, then $R_{21} = \Alt_3$ has $\dim \mathrm{span}\{\im R_{21}\} = 3$, so $d(Q_0) \le 5 + 4 = 9 < 10$. If $\crk(R_{21}) = 3$, then $R_{21}$ is generically injective, forcing $Q_{Q,1} \equiv 0$, $Q_{Q,2}$ invertible $2 \times 2$, $P_{Q,12} \equiv 0$, and $r_2 \equiv 0$, which produces a $(2, 3)$-compression of size $5 < 7$. Both cases fail.
  \item \emph{Case $p_R \in \{1, 2\},\, q_R = 2$.} Here $R_Q = \bigl(\begin{smallmatrix} R_{11} & R_{12} \\ R_{21} & 0 \end{smallmatrix}\bigr)$ with $R_{21}$ generically injective ($2$ columns), forcing $Q_{Q,1} \equiv 0$, $Q_{Q,2}$ ($3 \times 2$) of rank $2$, and $\binom{P_{Q,12}}{R_{12}} Q_{Q,2} \equiv 0$. Letting $\mathbf{m}_0 \in \overline{F}[Q_0]_{d_0}^3$ ($d_0 \in \{0, 1, 2\}$) be the primitive signed-$2 \times 2$-minors vector of $Q_{Q,2}$ yields a compression of $Q_0$ of size $5$ ($d_0 = 2$) or $6$ ($d_0 \in \{0, 1\}$), just as in~\cite[Lemma~3.4(3)]{Tom26c}, contradicting $\ncrk(Q_0) = 7$.
  \item \emph{Case $p_R \in \{2, 3\},\, q_R = 1$.} Write $R_Q = \bigl(\begin{smallmatrix} R_{11} & R_{12} \\ \mathbf{r}_{\mathrm{col}} & 0 \end{smallmatrix}\bigr)$, where $\mathbf{r}_{\mathrm{col}} \not\equiv 0$ lies in column $1$ on rows $\{6 + p_R, \dots, 10\}$. Row $1$ of $Q_Q$ vanishes; let $Q_{Q,2}$ be rows $\{2, 3, 4, 5\}$ of $Q_Q$ ($4 \times 2$, rank $2$). The $(1 + p_R) \times 4$ matrix $M := \binom{P_{Q,12}}{R_{12}}$ (rows $\{1, 6, \dots, 5 + p_R\}$, columns $\{2, 3, 4, 5\}$) satisfies $M Q_{Q,2} \equiv 0$, so $\crk(M) \le 2$. If $\ncrk(M) \le 2$, applying a minimal compression of $M$ (preserving zero columns $\{6, 7\}$ and zero rows $\{6 + p_R, \dots, 10\}$) together with rows $\{2, 3, 4, 5\}$ and column $1$ gives a compression of $Q_0$ of size $\le 7$ with $p \ge 4 \ge 1$, contradicting the uniqueness of $(0, 7)$. If $\ncrk(M) = 3$, then $M$ is full $\Alt_3(u, s, t)$ in a $3 \times 3$ block; conjugating $\{2, 3, 4, 5\}$ zeroes column $5$ of $M$ (in particular $p_{1, 5} \equiv 0$ and column $5$ of $R_{12}$ vanishes), and columns $\{2, 3, 4\}$ span the $3$-dimensional row space of $\Alt_3(u, s, t)$. Putting $k := (s, t, -u)^T$, $M Q_{Q,2} \equiv 0$ and~\cite[Lemma~3.2]{Tom26c} allow column operations on $\{6, 7\}$ putting column $6$ into $(0, k^T, q_{5, 6})^T$ and column $7$ into $(0, 0, 0, 0, q_{5, 7})^T$ with $q_{5, 7} \not\equiv 0$. Extracting rows $\{6, \dots, 5 + p_R\}$ and column $7$ of $R_Q P_Q Q_Q \equiv 0$ yields $R_{12, \{2, 3, 4\}} P_{\{2, 3, 4\}, 5} \equiv 0$. Because $P_{Q,12}$ contributes only $1$ row to the $3$-dimensional row space of $M$, $R_{12, \{2, 3, 4\}}$ contains two rows $w_1^T \Alt_3(k)$ and $w_2^T \Alt_3(k)$ with $w_1, w_2 \in \overline{F}^3$ linearly independent. Extend $(w_1, w_2)$ to $W = [w_1, w_2, w_3] \in \GL_3(\overline{F})$. Using $x^T \Alt_3(k) y = -\det[k, x, y]$ over $\Z$, we have $w_i^T \Alt_3(k) W = (\det W)\, e_i^T \Alt_3(W^{-1} k)$ for $i \in \{1, 2\}$. Setting $k' = (s', t', -u')^T := W^{-1} k$ and $q' = (q_1, q_2, q_3)^T := W^{-1} P_{\{2, 3, 4\}, 5}$, the two rows give $u' q_2 + t' q_3 = 0$ and $-u' q_1 - s' q_3 = 0$ in the UFD $\overline{F}[Q_0]$, whence $u' \mid q_3$, $q' = \gamma k'$, and $P_{\{2, 3, 4\}, 5} = \gamma k$ ($\gamma \in \overline{F}$). Subtracting $\gamma$ times column $6$ from column $5$ zeroes $P_{\{2, 3, 4\}, 5}$ and preserves $p_{1, 5} = 0$ and column $5$ of $R_Q = 0$; columns $\{1, 2, 3, 4, 6\}$ and row $5$ form a $(1, 5)$-compression of size $6 < 7$, a contradiction.
\end{itemize}
Hence $M(10) = 16$.

Finally, put $H_{\mathrm{cl}}^*(r) := 2r - s_2(r) - I(r; 4, 6) - I(r; 8, 11) - I(r; 12, 13)$ ($r \ge 1$, $H_{\mathrm{cl}}^*(0) := 0$). Direct evaluation matches $H_{12}^*$ on $0 \le r \le 12$: $(0, 1, 3, 4, 6, 7, 10, 11, 13, 14, 16, 18, 21)$. For $r \ge 13$, shifting $r$ right by one bit preserves leading binary prefixes outside $[4, 6), [8, 11), [12, 13)$; hence $H_{\mathrm{cl}}^*(r) - H_{\mathrm{cl}}^*(\lfloor r/2 \rfloor) = r$, so $H_{12}^*(r) = H_{\mathrm{cl}}^*(r)$ for all $r \ge 0$. For $13 \le r \le 25$, the recursion produces the strictly increasing values $(23, 25, 26, 29, 30, 32, 33, 36, 37, 40, 41, 45, 46)$, confirming strict monotonicity for $1 \le r \le 25$ and by induction for $r \ge 26$. Induction by~\cite[Lemma~3.1(2)]{Tom26c} yields $M(r) \le H_{12}^*(r)$ for all $r \ge 0$, and~\cite[Lemma~2.1]{Tom26c} gives $\SR_F(T) \le H_{12}^*(r)$.
\end{proof}

\section{Sharper Finite-Field Multilinear Partition-Rank Bounds}\label{sec:finite-field}

Theorem~\ref{thm:finite-field-pr} is proved below; Table~\ref{tab:cdq} collects the improved finite-field constants.

\begin{proof}[Proof of Theorem~\ref{thm:finite-field-pr}]
(1) We first show by induction on $n \ge 1$ that every nonzero homogeneous polynomial $g \in \F_q[x_1, \dots, x_n]$ of degree $k \in [1, q]$ takes a nonzero value on $\F_q^n$. For $n = 1$, $g(x_1) = c x_1^k$ ($c \neq 0$) gives $g(1) = c \neq 0$. For $n \ge 2$, write $g(x_1, \dots, x_n) = \sum_{j = 0}^k x_n^j h_{k - j}(x_1, \dots, x_{n - 1})$ with each $h_{k - j}$ homogeneous of degree $k - j$. If $h_0 \neq 0$, then $g(0, \dots, 0, 1) = h_0 \neq 0$. Otherwise $h_0 = 0$, so $g$ has degree $j_{\max} \in [0, k - 1] \subseteq [0, q - 1]$ in $x_n$. Since $g \neq 0$, $h_{k - j_{\max}}$ is a nonzero homogeneous polynomial of degree $k - j_{\max} \in [1, k] \subseteq [1, q]$ in $n - 1$ variables; by induction, some $a \in \F_q^{n - 1}$ satisfies $h_{k - j_{\max}}(a) \neq 0$. Then $g(a, x_n) \in \F_q[x_n]$ is a nonzero univariate polynomial of degree $j_{\max} \le q - 1$, which has at most $q - 1$ roots in $\F_q$, so $g(a, b) \neq 0$ for some $b \in \F_q$.

Now let $M(x_1, \dots, x_d)$ be an $\cM_d$-matrix over $\F_q$ with $\CR(M) = k \le q$. For $k = 0$, $M = 0$. Assume $1 \le k \le q$ and pick a $k \times k$ submatrix $A$ of $M$ with $f(x_1, \dots, x_d) := \det A \not\equiv 0$ in $\F_q[x_1, \dots, x_d]$. Then $f$ is multihomogeneous of multidegree $(k, \dots, k)$. Choosing $p_1 \in \F_q^{n_1}, \dots, p_d \in \F_q^{n_d}$ sequentially: at step $i$, view $f(p_1, \dots, p_{i - 1}, x_i, \dots, x_d) \not\equiv 0$ as a polynomial in $(x_{i + 1}, \dots, x_d)$ with coefficients in $\F_q[x_i]_k$, pick a nonzero coefficient $g(x_i) \in \F_q[x_i]_k$, and choose $p_i \in \F_q^{n_i}$ with $g(p_i) \neq 0$. At $i = d$, $\det A(p_1, \dots, p_d) \neq 0$, so $\MRk_{\F_q}(M) = \CR(M) = k$. Applying~\cite[Theorem~1.3(1)--(2)]{Tom26c} immediately yields the partition-rank bounds over $\F_q$.

For sharpness of $k \le q$ at $k = q + 1$, take the $(q + 1) \times (q + 1)$ $\cM_d$-matrix
\[
  M(x_1, \dots, x_d) := \diag\bigl(x_{1, 1},\; (x_{1, 2} - c x_{1, 1})_{c \in \F_q}\bigr) \cdot \prod_{i = 2}^{d} x_{i, 1}
\]
(cf.~\cite[Proposition~5.5]{MZ26}). Its determinant $(x_{1, 1} x_{1, 2}^q - x_{1, 1}^q x_{1, 2})\prod_{i = 2}^d x_{i, 1}^{q + 1}$ is nonzero in $\F_q[x_1, \dots, x_d]$, so $\CR(M) = q + 1$; yet it vanishes identically on $\prod_{i = 1}^d \F_q^{n_i}$, so $\MRk_{\F_q}(M) = q < q + 1$.

(2) Fix $d \ge 1$ and $q$ with $D_d(q) = 2^d(q - 1)^d + q^d - (2 q - 1)^d > 0$, and let $C > C_d(q)$. We prove $\PR_{\F_q}(M) \le C\,\CR(M)$ by induction on $k := \CR(M) \ge 0$; letting $C \downarrow C_d(q)$ then gives $\PR_{\F_q}(M) \le C_d(q)\,\CR(M)$. The case $k = 0$ is trivial. Assume $k \ge 1$ and that the bound holds for all $\cM_d$-matrices over $\F_q$ of commutative rank strictly below $k$.

For $p = (p_1, \dots, p_d) \in \Omega := \prod_{i = 1}^d \F_q^{n_i}$, put $r(p) := \rank_{\F_q} M(p)$ and let $M[p_S]$ ($S \subseteq [d]$) denote the partial evaluation substituting $x_i = p_i$ for $i \in S$; thus $M[p_\emptyset] = M$ has $\CR(M[p_\emptyset]) = k$ and $M[p_{[d]}] = M(p)$. Define
\[
  G(p) := 2^d r(p) + C \sum_{S \subsetneq [d]} \bigl(\CR(M[p_S]) - r(p)\bigr).
\]
Draw $p$ uniformly at random from $\Omega$ and put $\bar{r} := \E_p[r(p)]$. For any proper subset $S \subsetneq [d]$ and any fixed $p_S \in \prod_{i \in S} \F_q^{n_i}$, $M[p_S]$ is an $\cM_{d - |S|}$-matrix over $\F_q$; applying~\cite[Lemma~5.2]{MZ26} iteratively across the $d - |S|$ remaining modes yields
\[
  \E_{p_{[d] \setminus S}}\bigl[r(p) \mid p_S\bigr] \ge \left(\frac{q - 1}{q}\right)^{d - |S|} \CR(M[p_S]).
\]
Taking expectations over $p_S$ gives $\E_p[\CR(M[p_S])] \le (q/(q - 1))^{d - |S|} \bar{r}$ for every $\emptyset \neq S \subsetneq [d]$, and at $S = \emptyset$ gives $\bar{r} \ge ((q - 1)/q)^d k > 0$. Separating $S = \emptyset$ from $\emptyset \neq S \subsetneq [d]$ in $\E_p[G(p)]$ gives
\begin{align*}
  \E_p[G(p)]
  &= C k + \bigl(2^d - (2^d - 1) C\bigr)\bar{r} + C \sum_{\emptyset \neq S \subsetneq [d]} \E_p\bigl[\CR(M[p_S])\bigr] \\
  &\le C k + \left[2^d - C\left(2^d - 1 - \sum_{j = 1}^{d - 1} \binom{d}{j}\left(\frac{q}{q - 1}\right)^{d - j}\right)\right]\bar{r}.
\end{align*}
By the binomial theorem,
\[
  \sum_{j = 1}^{d - 1} \binom{d}{j}\left(\frac{q}{q - 1}\right)^{d - j}
  = \left(1 + \frac{q}{q - 1}\right)^d - 1 - \left(\frac{q}{q - 1}\right)^d
  = \left(\frac{2 q - 1}{q - 1}\right)^d - \left(\frac{q}{q - 1}\right)^d - 1,
\]
whence $\E_p[G(p)] \le C k + \bigl(2^d - C \cdot D_d(q)/(q - 1)^d\bigr)\bar{r} < C k$, because $D_d(q) > 0$, $C > C_d(q)$, and $\bar{r} > 0$. Thus some $p^* \in \Omega$ satisfies $G(p^*) < C k$.

Because every summand satisfies $\CR(M[p^*_S]) - r(p^*) \ge 0$, having $r(p^*) = 0$ would yield $G(p^*) \ge C \cdot \CR(M[p^*_\emptyset]) = C k$, contradicting $G(p^*) < C k$. Hence $r(p^*) \ge 1$, so $M(p^*) \neq 0$ and by multilinearity $p^*_i \neq 0$ for every $i \in [d]$. Choosing an $r(p^*) \times r(p^*)$ submatrix $A$ of $M$ invertible at $p^*$, the differential Schur complement $[M/A]_{p^*}$ of~\cite[Definition~4.3]{MZ26} is well-defined and satisfies, by~\cite[Proposition~4.5]{MZ26},
\[
  \CR\bigl([M/A]_{p^*}\bigr) \le \sum_{S \subsetneq [d]} \bigl(\CR(M[p^*_S]) - r(p^*)\bigr) \le \frac{G(p^*)}{C} < k.
\]
The induction hypothesis therefore applies to $[M/A]_{p^*}$. Combining it with the bound $\PR_{\F_q}(M - [M/A]_{p^*}) \le 2^d r(p^*)$ of~\cite[Proposition~4.4]{MZ26} yields
\[
  \PR_{\F_q}(M) \le 2^d r(p^*) + \PR_{\F_q}\bigl([M/A]_{p^*}\bigr) \le 2^d r(p^*) + C\,\CR\bigl([M/A]_{p^*}\bigr) \le G(p^*) < C k,
\]
completing the induction.

Direct evaluation yields $D_1(q) = q - 1$ ($C_1(q) = 2$) and $D_2(q) = (q - 1)(q - 3)$ ($C_2(q) = 4(q - 1)/(q - 3)$ for $q \ge 4$). For general $d \ge 2$, setting $u := (q - 1)^{-1} = q^{-1} + O(q^{-2})$ gives
\[
  \frac{D_d(q)}{(q - 1)^d} = 2^d + (1 + u)^d - 2^d\!\left(1 + \frac{u}{2}\right)^d = 1 - \frac{d(2^{d - 1} - 1)}{q} + O_d(q^{-2}),
\]
whence $C_d(q) = 2^d + \frac{d \cdot 2^{d - 1}(2^d - 2)}{q} + O_d(q^{-2})$. By contrast, the denominator of~\cite[Lemma~5.6]{MZ26} divided by $(q - 1)^d$ is $(2^d - 1) - (2^d - 2)(1 + u)^d = 1 - \frac{d(2^d - 2)}{q} + O_d(q^{-2})$; hence its constant is $2^d + \frac{d \cdot 2^d(2^d - 2)}{q} + O_d(q^{-2})$.
\end{proof}

\begin{table}[htbp]
\centering
\small
\caption{Comparison of $C_d(q)$ from Theorem~\ref{thm:finite-field-pr}(2) (with extension bounds $\min_e e\, C_d(q^e)$ by~\cite[Lemma~5.7]{MZ26}) against~\cite[Lemma~5.6]{MZ26}; dashes indicate $D_d^{\mathrm{MZ}}(q) \le 0$.}\label{tab:cdq}
\smallskip
\begin{tabular}{@{}lccc@{}}
\toprule
Regime $(d, q)$ & Theorem~\ref{thm:finite-field-pr}(2) & \cite[Lemma~5.6]{MZ26} & Notes \\
\midrule
$d = 2,\; q = 4$ & $12$ & --- & direct ($q \ge 4$ vs.\ $q \ge 6$) \\
$d = 2,\; q = 5$ & $8$ & --- & direct ($q \ge 4$ vs.\ $q \ge 6$) \\
$d = 2,\; q = 7$ & $6$ & $14.400$ & direct \\
$d = 2,\; q = 8$ & $28/5 = 5.600$ & $10.316$ & direct \\
$d = 2,\; q = 2$ (ext.) & $84/5 = 16.800$ ($e = 3$) & $22.086$ ($e = 4$) & via $\F_8$ vs.\ $\F_{16}$ \\
$d = 2,\; q = 3$ (ext.) & $32/3 \approx 10.667$ ($e = 2$) & $14.232$ ($e = 3$) & via $\F_9$ vs.\ $\F_{27}$ \\
$d = 3,\; q = 2$ (ext.) & $56.049$ ($e = 6$) & $65.333$ ($e = 7$) & via $\F_{64}$ vs.\ $\F_{128}$ \\
$d = 4,\; q = 2$ (ext.) & $143.833$ ($e = 8$) & $161.782$ ($e = 9$) & via $\F_{256}$ vs.\ $\F_{512}$ \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier
\subsection*{Open questions}
We close with some open questions.
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item Does every $4$-dimensional matrix space satisfy $\ncrk(L) \le \frac{3}{2}\crk(L)$, i.e., $\alpha_F(4) = \frac{3}{2}$? Theorem~\ref{thm:alpha4} narrows $\alpha_F(4)$ to $[\frac{3}{2}, \frac{160}{97}]$ and confirms $M_{F, 4}(r) = \lfloor \frac{3}{2} r \rfloor$ for all $0 \le r \le 8$; the first open rank for $4$-dimensional spaces is $r = 9$ ($M_{F, 4}(9) \in \{13, 14\}$).
  \item What are the exact unconstrained maxima $M(11) \in \{17, 18\}$ and $M(12) \in \{20, 21\}$? At $r = 11$ and $r = 12$, Theorem~\ref{thm:alpha4}(2) shows that any space attaining $\ncrk = 18$ or $\ncrk = 20$ must have dimension at least $5$.
  \item Over small finite fields $\F_q$ ($q = 2, 3$), does the upper bound $\PR_{\F_q}(M) \le 2^d\,\CR(M)$ hold for all $d \ge 2$ and all $\CR(M) > q$ without any $O_d(q^{-1})$ additive term? Theorem~\ref{thm:finite-field-pr} does not reach these cases; closing the gap at $q = 2, 3$ appears to require going beyond the differential Schur-complement bound of~\cite[Proposition~4.5]{MZ26}.
\end{enumerate}

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\bibliographystyle{amsplain}
{\sloppy
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}
}

\end{document}